\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,top=28mm,bottom=27mm,left=30mm,right=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,fit,calc}
\usepackage[small,bf]{caption}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Classifying graph norms by cut-percolation},pdfauthor={V\'{a}clav Rozho\v{n}},pdfkeywords={graph norms, cut-percolation, finite reflection groups, stable folds, hypergraphs, recognition}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\setlist{topsep=.4em,itemsep=.16em,parsep=0pt}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cF}{\mathcal F}
\newcommand{\Fold}{\operatorname{Fold}}

\newcommand{\suppref}[2]{\hyperref[supp:#1]{Supplement~S\ref*{supp:#1}}}
\definecolor{wallblue}{HTML}{285777}
\definecolor{foldorange}{HTML}{AC592D}
\definecolor{mistblue}{HTML}{E4EEF2}
\definecolor{mistorange}{HTML}{F7EBE1}
\title{Classifying graph norms by cut-percolation\thanks{The mathematical arguments, manuscript and Lean development were prepared with OpenAI's Codex (GPT-6) at the author's direction.}}
\author{V\'{a}clav Rozho\v{n}}
\date{December 7, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that a connected bipartite graph is weakly norming if and only if it can be folded onto a single edge. This gives a geometric characterization of graph norms and settles the connected case of a conjecture of Conlon and Lee.
\end{abstract}

\section{Introduction}
Let $H=(L,R;E)$ be a finite simple bipartite graph with two distinguished vertex parts and $m=|E|>0$. We call $H$ a \emph{bigraph}. Given a bounded measurable real-valued kernel $W$ on the product of two probability spaces $(X,\mu)$ and $(Y,\nu)$, sample one independent variable per vertex and form the homomorphism density
\begin{equation}\label{eq:hom}
 t_H(W)=\int_{X^L\times Y^R}\prod_{uv\in E} W(x_u,y_v)\,
                           d\mu^L(\mathbf{x})\,d\nu^R(\mathbf{y}).
\end{equation}
For a zero-one matrix with uniform measures, this is the probability that a random part-preserving map sends every edge to an edge. Hatami~\cite{HAT} studied two functionals obtained by taking an $m$th root,
\[
       N_H^{\mathrm w}(W)=t_H(|W|)^{1/m},
       \qquad
       N_H(W)=|t_H(W)|^{1/m}.
\]
The distinction appears when $W$ takes both signs. The first functional forgets the signs of the individual factors. In the second, different assignments in~\eqref{eq:hom} can cancel. The classification problem for graph norms is discussed by Lov\'{a}sz~\cite[Section~14.1]{LOV}. Here we ask which bigraphs give a norm, or a seminorm, on bounded real kernels modulo equality almost everywhere.

For an even cycle, the answer has a familiar geometric proof. Reflect the cycle across a line through two opposite vertices. The reflection interchanges two paths with the same endpoints. Conditioning on the two endpoint variables exposes a Cauchy--Schwarz inequality. Conlon and Lee~\cite[Theorems~3.3 and~3.4]{CL} found that, for many graphs, a sequence of such inequalities proves the triangle inequality. Their combinatorial rule starts with a marked edge. At each step one keeps the pattern on one side of a reflection and copies it to the other. If all edges can be marked, the bigraph is \emph{cut-percolating}. Equivalently, composing the corresponding maps in reverse copying order sends every edge to one edge.

The preceding paper~\cite{R} showed that the graphs obtained by this procedure are precisely the reflection bigraphs of finite Coxeter groups. It left open whether every weakly norming bigraph admits the procedure. Here we prove that it does. The proof starts with the analytic inequality and constructs a cut involution across any prescribed nontrivial partition of either vertex part.

\subsection{Main results}
Definition~\ref{def:seven} in Section~\ref{sec:prelim} gives the seven conditions below in the same order. The last three use the same cut in two ways. The oriented map copies one side of the cut, while the involution exchanges the two sides.

\begin{theorem}[Weakly norming bigraphs]\label{thm:weak}
Let $H$ be a finite connected simple bigraph with at least one edge. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.9em]
\item $N_H^{\mathrm w}$ is a norm.
\item $H$ satisfies the decorated weak H\"older inequality.
\item $H$ has the step Sidorenko property.
\item $H$ is a reflection bigraph of a finite Coxeter system.
\item $H$ is cut-percolating.
\item $\Fold(H)$ acts transitively on the edges of $H$.
\item $\Fold(H)$ acts transitively on each of the two vertex parts.
\end{enumerate}
\end{theorem}
Conditions (iv)--(vii) were shown equivalent in~\cite[Theorem~1.1]{R}. The new implication (i)$\Rightarrow$(vii) joins them to the analytic conditions and proves Conlon and Lee's Conjecture~6.2 for connected bigraphs~\cite{CL}.

For the signed functional $N_H$, the wall of a fold matters. If the wall contains an edge, its kernel factor persists when the decoration on either side is copied. A fold is \emph{stable} if its wall is an independent set. When all folds are stable, conditional Cauchy--Schwarz works for real kernels of either sign.
\begin{theorem}[Real graph norms]\label{thm:signed}
For a finite connected simple bigraph $H$ with an edge, $N_H$ is a seminorm exactly when some word of oriented stable folds sends every edge to one edge. It is a norm exactly when such a word exists and $H$ contains a simple path of three edges.
\end{theorem}
Among connected bigraphs giving a seminorm, Lee and Sidorenko proved that definiteness fails precisely for a single edge and for stars with an even number of edges~\cite[Theorem~4.1]{LS}. On a star with $d$ leaves on the right, $t_H(W)$ is the $d$th moment of $x\mapsto\int W(x,y)\,d\nu(y)$. For even $d$, the absolute $d$th root is an $L^d$ seminorm of this marginal, which vanishes on many nonzero kernels. On $C_{2k}$, $k\ge2$, the path condition holds.

Every collapsing word yields a transitive group action on the edges. The converse holds for ordinary folds by Theorem~\ref{thm:weak}. Conlon and Lee asked for its signed counterpart in Conjecture~6.3~\cite{CL}, using the term \emph{norming} for the seminorm property. The following example settles its sufficient direction negatively.
\begin{theorem}[Twelve-vertex counterexample]\label{thm:counter}
Replace every vertex in one part of $C_6$ by three twins. On the resulting twelve-vertex bigraph the stable involutions generate an edge-transitive group, but $N_H$ fails the triangle inequality. The failure already occurs for two explicit $2\times3$ kernels, and also for symmetric step kernels.
\end{theorem}

These structural descriptions yield a recognition algorithm. The earlier reduction in~\cite[Theorem~1.2]{R} used an oracle for graph isomorphism. The new algorithm identifies the fibres of a spectral projection by propagating their labels from one edge.
\begin{theorem}[Recognition]\label{thm:algorithm}
For a finite simple bigraph with at least one edge, one can decide in deterministic polynomial time whether $N_H^{\mathrm w}$ is a norm, whether $N_H$ is a seminorm, and whether $N_H$ is a norm. Time is measured in the bit model for an explicitly given bigraph.
\end{theorem}

The weak classification also extends to hypergraphs. In a finite $r$-partite $r$-uniform hypergraph the $r$ parts are distinguished and every edge uses one vertex per part. We use the product of the $r$ corresponding probability spaces for the kernel variables. A reflection presentation now has one standard parabolic subgroup for each part.
\begin{theorem}[Partite hypergraphs]\label{thm:higher}
Let $r\ge1$ and let $H$ be a finite simple $r$-partite $r$-uniform hypergraph with at least one edge, after discarding unused vertices. Then $H$ is weakly norming if and only if it is cut-percolating, if and only if it has a finite Coxeter reflection presentation. This includes disconnected hypergraphs.
\end{theorem}
For example, the flags $A_1\subset A_2\subset A_3\subset[4]$ with $|A_i|=i$ form a three-partite hypergraph with $24$ chambers, one for each ordering of $[4]$. For a general hypergraph, knowing its projections onto pairs of sorts need not specify which tuples form edges. The proof of Theorem~\ref{thm:higher} keeps the edges themselves as the underlying set and studies the partitions obtained by fixing one coordinate.

\subsection{Definitions and prior work}\label{sec:prelim}
\begin{definition}[The seven conditions]\label{def:seven}
Throughout, $H=(L,R;E)$ has $m>0$ edges. Its two parts are distinguished, so every isomorphism maps the left part to the left part and the right part to the right part.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.9em]
\item \emph{Weakly norming.} For every pair of probability spaces $(X,\mu),(Y,\nu)$, take the real vector space of bounded jointly measurable kernels $W\colon X\times Y\to\mathbb R$ modulo equality $\mu\times\nu$-almost everywhere. The functional $N=N_H^{\mathrm w}$ is a norm on this space if it is nonnegative, $N(W)=0$ exactly when $W=0$ almost everywhere, $N(cW)=|c|N(W)$ for every $c\in\mathbb R$, and $N(U+W)\le N(U)+N(W)$. Requiring these laws for every such pair makes $H$ \emph{weakly norming}. The same quantifier applies to $N_H$ in Theorem~\ref{thm:signed}. For a seminorm one drops the requirement that $N(W)=0$ imply $W=0$ almost everywhere.
\item \emph{Decorated weak H\"older inequality.} On every such pair of spaces assign a nonnegative bounded measurable kernel $W_e$ to each edge $e$. Write $t_H((W_e)_e)$ for the integral in~\eqref{eq:hom} with factor $W_{uv}(x_u,y_v)$ on the edge $uv$. The required inequality is
\begin{equation}\label{eq:holder}
 t_H((W_e)_e)\ \le\ \prod_{e\in E} t_H(W_e)^{1/m}.
\end{equation}
In each factor on the right, every edge receives the single kernel $W_e$.
\item \emph{Step Sidorenko property.} Take a symmetric measurable $W\colon[0,1]^2\to[0,1]$ and a finite measurable partition $\mathcal P$ of $[0,1]$ into cells of positive Lebesgue measure $\lambda$. For $x\in A$, $y\in B$, where $A,B\in\mathcal P$, put
\[
 W_{\mathcal P}(x,y)=\frac{1}{\lambda(A)\lambda(B)}
                 \int_{A\times B}W\,d(\lambda\times\lambda).
\]
Thus $W_{\mathcal P}$ is the conditional average given both partition cells. One requires $t_H(W_{\mathcal P})\le t_H(W)$ for every $W$ and $\mathcal P$, using Lebesgue measure on both parts.
\item \emph{Reflection bigraph.} A finite Coxeter system $(G,S)$ is a finite group on generators $S$ with presentation $\langle S\mid (st)^{m_{st}}=1\ (s,t\in S)\rangle$, where $m_{ss}=1$ and $m_{st}=m_{ts}\ge2$ are integers for $s\ne t$. Its standard parabolic subgroup $G_I$ is generated by $I\subseteq S$. A reflection presentation of a connected bigraph identifies its two parts with the left coset spaces $G/G_I$ and $G/G_J$ for $I,J\subseteq S$ with $I\cup J=S$. Two cosets form an edge exactly when they intersect. Equivalently, the edges are $(gG_I,gG_J)$ for $g\in G$. The empty generating set gives the one-edge bigraph.
\item \emph{Cut-percolating.} A cut involution is a nonidentity, part-preserving automorphism $\sigma$ with $\sigma^2=1$ such that the complement of its fixed set $Z$ splits into sides $U$ and $\sigma(U)$ with no edge between them. The fixed set is its \emph{wall}. The involution is \emph{atomic} when $H-Z$ has exactly two connected components, as in Figure~\ref{fig:crossing}. Choosing $U$ as the side to keep gives the \emph{oriented fold} $f$ that fixes $U\cup Z$ pointwise and sends each vertex in $\sigma(U)$ to its image under $\sigma$. It induces an edge map by acting on both endpoints. A word $f_1,\ldots,f_k$ in chronological order acts by $f_k\circ\cdots\circ f_1$. The bigraph is cut-percolating if some such map sends all edges to a single edge. The empty word acts as the identity.
\item \emph{Edge transitivity.} Let $\Fold(H)$ be the group of part-preserving automorphisms generated by all cut involutions. Its elements are finite compositions of the involutions, including the empty composition. It acts transitively on edges if, for any $uv,u'v'\in E$ with $u,u'\in L$, some $g\in\Fold(H)$ satisfies $g(u)=u'$ and $g(v)=v'$.
\item \emph{Transitivity on each part.} For every $u,u'\in L$ there is a $g\in\Fold(H)$ with $g(u)=u'$. The same condition holds separately for every $v,v'\in R$. The two choices of group element may differ.
\end{enumerate}
\end{definition}

In the real reflection representation of a finite Coxeter system the mirrors divide space into chambers~\cite{HUM}. For the hypergraph extension, one standard parabolic is chosen for each of the $r$ parts, and $r$ cosets form a hyperedge if they have a common representative. Section~\ref{sec:higher} treats this construction also for disconnected hypergraphs.

Hatami established the analytic H\"older characterization~\cite[Theorem~2.8]{HAT}. Kr\'{a}l', Martins, Pach and Wrochna introduced the step Sidorenko property~\cite{KMPW}. For connected graphs, its equivalence to weak norming was proved for symmetric graphons in~\cite[Corollary~3.24 and Theorem~3.25]{DGHRR}. The connected case agrees with the convention of two distinguished parts~\cite[Theorem~1.3]{LS}. Sidorenko proved edge transitivity under the full automorphism group~\cite{SID}. Conlon and Lee proved that reflection graphs and reflection hypergraphs are weakly norming by constructing percolating sequences~\cite[Theorems~1.2 and~5.1]{CL}. Coregliano characterized cut-percolation using fold-stable colorings~\cite[Theorem~8.1]{CORE}. Our convention that a cut involution exchanges its two open sides is the clarified convention in~\cite[Remarks~2.8--2.9]{R}. For incidence bigraphs of simple two-designs the implication from weak norming to cut-percolation was already proved in~\cite[Theorem~1.3]{R}.

Section~\ref{sec:weak} extracts an atomic fold from~\eqref{eq:holder}. Section~\ref{sec:counter} develops the counterexample before Section~\ref{sec:signed} proves the stable-word criterion. Section~\ref{sec:algorithm} turns the two classifications into algorithms. Section~\ref{sec:higher} treats higher uniformity. Appendix~\ref{sec:verify} identifies the Lean declarations, the finite calculations, and the portions of the signed converse that use the written type analysis.

\section{Extracting a fold from the weak norm}\label{sec:weak}

Suppose that $H$ is connected, has an edge and is weakly norming. By the classification in~\cite[Theorem~1.1]{R}, it suffices to show that the group generated by fold involutions acts transitively on each vertex part.

\begin{proposition}[An atomic fold across a cut]\label{prop:cross}
For every partition $L=C\sqcup D$ into two nonempty sets, some atomic cut involution takes a vertex of $C$ to a vertex of $D$.
\end{proposition}

Choose a marked vertex on each side of the prescribed partition. A consequence of H\"older says that whenever a mixed term survives in a certain positive quadratic form, terms with both marks mapped to the same target mark must survive as well. The identity map supplies the mixed term. We refine the target until a term of the second kind exhibits two connected copies of the same region, attached to the very same outside vertices. Swapping those copies gives the involution. Figure~\ref{fig:crossing} shows what this last step recovers on a six-cycle.

\begin{figure}[htbp]\centering
\begin{minipage}[c]{.32\linewidth}\centering
\begin{tikzpicture}[scale=.85,every node/.style={font=\small}]
  \fill[mistblue,rounded corners=4pt] (-1.55,-.95) rectangle (-.62,.95);
  \fill[mistorange,rounded corners=4pt] (.62,-.95) rectangle (1.55,.95);
  \draw[densely dashed,gray] (0,-1.75)--(0,1.75);
  \foreach \i/\angle in {0/150,1/90,2/30,3/-30,4/-90,5/-150}
    \coordinate (p\i) at (\angle:1.35);
  \draw[thick] (p0)--(p1)--(p2)--(p3)--(p4)--(p5)--cycle;
  \foreach \i/\angle in {0/150,2/30,4/-90}{
    \fill (p\i) circle (2.5pt);\path (p\i) ++(\angle:.32) node[fill=white,inner sep=.5pt] {$\i$};}
  \foreach \i/\angle in {1/90,3/-30,5/-150}{
    \draw[fill=white] (p\i) circle (2.5pt);\path (p\i) ++(\angle:.32) node[fill=white,inner sep=.5pt] {$\i$};}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.63\linewidth}
\caption{Split the filled vertices as $\{0\}\sqcup\{2,4\}$ and mark $0$ and $2$. The vertices strictly nearer $0$ form $\{0,5\}$, those strictly nearer $2$ form $\{2,3\}$, and the common boundary is $\{1,4\}$. The involution swaps $0$ with $2$ and $5$ with $3$. Each matched pair has the same outside neighbours.}\label{fig:crossing}
\end{minipage}
\end{figure}

\subsection{A positive quadratic form}
A finite weighted target has left and right state sets, a nonnegative activity for each state and a nonnegative weight for each pair of opposite states. Each assignment $\xi$ of states to vertices of $H$ has weight $\wt(\xi)$ equal to the product of all vertex and edge factors. We allow zero weights. Normalizing activities to probability measures multiplies all partition functions below by the same factor.

The following consequence of decorated H\"older is related to the covariance test in \cite[Appendix A]{R}. Using the arithmetic mean gives an uncentered quadratic form. This is the only analytic inequality needed below.
\begin{lemma}\label{lem:positivity}
For any such target and any real function $g$ of a left state,
\begin{equation}\label{eq:basic}
\sum_{\xi}\wt(\xi)
 \left(\sum_{u\in C}\deg(u)g(\xi(u))\right)
 \left(\sum_{v\in D}\deg(v)g(\xi(v))\right)\ge0 .
\end{equation}
\end{lemma}
\begin{proof}
In the partition function $Z(s,t)$, multiply each edge weight at a left vertex $u$ by $\exp(sg(\xi(u)))$ for $u\in C$ and by $\exp(tg(\xi(u)))$ for $u\in D$. Let $p$ be the fraction of edges incident to $C$. Decorated H\"older for weakly norming bigraphs \cite{HAT,CORE}, followed by weighted arithmetic--geometric mean, gives
\[
 Z(s,t)\le Z(s,s)^p Z(t,t)^{1-p}\le pZ(s,s)+(1-p)Z(t,t).
\]
For completeness, the first inequality follows directly from the norm triangle inequality. Work with normalized probability measures and two nonnegative edge kernels $U,V$, each normalized to have graph norm one. The mixed integral is a term in the nonnegative expansion of $t_H(U+V)$, hence is at most $2^m$. Apply this bound to $U^{\otimes k},V^{\otimes k}$ on product spaces. Their norms are one, and the mixed integral becomes the $k$th power of the original one. Taking $k$th roots and letting $k$ grow gives the bound one. Rescaling the two kernels gives the claimed exponents, and zero norms follow by continuity.

Subtract $Z(s,t)$ from the arithmetic mean on the right. The resulting smooth function has a minimum at $(0,0)$ and vanishes along $s=t$. Its Hessian there is positive semidefinite, and $(1,1)$ is in its kernel. The Hessian consequently has mixed entry $-a$ for some $a\ge0$. Only $-Z(s,t)$ contributes to that entry, so $Z_{st}(0,0)=a\ge0$. Differentiating the finite sum for $Z$ gives exactly~\eqref{eq:basic}.
\end{proof}

We will repeatedly use targets with a projection to $H$. Each target state has a \emph{type} in the appropriate part of $H$. We give weight zero to every state pair whose types are nonadjacent. Any assignment of nonzero weight then projects to an endomorphism $f:H\to H$. Each type may have any finite number of states, and weights within the allowed type pairs are arbitrary. Such a target is called an $H$-typed target. In particular, $H$ itself, with one state of weight one per vertex and unit weights on edges, is available. Multiplying activities by factors depending on the type, or adding auxiliary states to each type, gives another permitted target.

Write a \emph{pair} as $s=(u_0,u_1)\in C\times D$ and set $b_s=\deg(u_0)\deg(u_1)>0$. The letter $t=(a_0,a_1)$ denotes a target pair. For a set $\cF(t)$ of records $(s,f)$ with $f(u_0),f(u_1)\in\{a_0,a_1\}$, consider the property
\begin{equation}\label{eq:inv}
 \sum_{(s,f)\in\cF(t)}b_s
       \sum_{\xi:\,\pi\xi=f}\wt(\xi)\,
             g(\xi(u_0))g(\xi(u_1))\ge0
\end{equation}
for every finite $H$-typed target with type map $\pi$ and every signed left-state function $g$ supported on types $a_0,a_1$. We call a record \emph{diagonal of type $i$} if both marks map to $a_i$, and \emph{mixed} if their images differ.

We use two consequences of \eqref{eq:inv}. First, if $(t,\mathrm{id})\in\cF(t)$, then records of both diagonal types exist. Indeed, take the target $H$ and let $g$ have independent scalar values at the two marks. The resulting quadratic form in those scalars is positive semidefinite. Its mixed coefficient is positive since the identity contributes and all multiplicities are positive. Hence both diagonal coefficients are positive. Second, we can restrict a positive sum to records maximizing an integer exponent whenever that exponent is implemented by positive weights and has a common upper bound. Divide by the corresponding power and pass to the limit. The restricted sum still satisfies \eqref{eq:inv} for every choice of the original target and observable. The same argument extracts a common lower bound using a parameter tending to zero.

\subsection{Enlarging two marked regions}
We maintain a nonempty set $\cP\subseteq C\times D$. For each $s\in\cP$ there are disjoint connected vertex sets $S_0(s),S_1(s)$ containing the respective marks. For each $t\in\cP$ there is a positive sum \eqref{eq:inv} with the identity record. Every record in it has source $s\in\cP$, and $f$ maps each source set $S_j(s)$ isomorphically onto the target set $S_i(t)$ containing $f(u_j)$. Initially take all pairs, the two singleton sets, and all records with the stated marker images. Lemma~\ref{lem:positivity} gives \eqref{eq:inv} with this initialization.

The following enlargement makes the source of the symmetry visible. The strict nearest regions will give the exchanged halves. Ties eventually supply the fixed boundary. For each pair define
\begin{align*}
 h_s(z)&=\min_{i=0,1}\dist_H(z,S_i(s)),\qquad
 B(s)=\sum_{z\in V(H)}h_s(z),\\
 U_i(s)&=\{z:\dist_H(z,S_i(s))<\dist_H(z,S_{1-i}(s))\}.
\end{align*}
The two $U_i(s)$ are disjoint, contain the corresponding $S_i(s)$, and are connected. Indeed, along a shortest path from a vertex in $U_i(s)$ to $S_i(s)$ the strict inequality persists.

\paragraph{Selecting the distance equalities.}
Keep as possible targets the pairs maximizing $B(s)$ over $\cP$. For each such $t$, give a state of type $z$ the extra activity $\gamma^{h_t(z)}$. On every record,
\[
 h_t(fz)\le h_s(z),\qquad
 \sum_z h_t(fz)\le B(s)\le B(t).
\]
The first inequality follows by mapping a shortest path to a nearest source set. Extracting the coefficient of $\gamma^{B(t)}$ preserves the identity record and restricts us to maximizing sources and to maps satisfying
\begin{equation}\label{eq:distance}
                       h_t(fz)=h_s(z)\quad\text{for every }z.
\end{equation}
If both source sets map to $S_i(t)$, the path argument also gives $\dist(fz,S_i(t))\le h_s(z)$. Equality in \eqref{eq:distance} then implies that $f$ misses $U_{1-i}(t)$ entirely.

There is no target edge between $U_0(t)$ and $U_1(t)$. Otherwise give this edge weight $M$ in the one-state-per-type target, leaving all other allowed weights one. The two diagonal coefficients $\alpha,\beta$ are independent of $M$, since diagonal maps miss one of the regions. In the quadratic form $\alpha x^2+2\eta xy+\beta y^2$, the identity contributes a positive multiple of $M$ to $\eta$ and all other contributions to $\eta$ are nonnegative. For sufficiently large $M$ this contradicts $\eta^2\le\alpha\beta$.

\paragraph{Counting components.}
For a remaining record consider the connected components of the two induced preimages $H[f^{-1}(U_i(t))]$. Every such component contains a whole source set $S_j(s)$. To see this, take $z$ in the component, and any shortest path from $z$ to either nearest source set. Its image starts in $U_i(t)$ and has length $h_s(z)=h_t(fz)$. It must end in $S_i(t)$, the unique nearest target set, and it is a shortest path to that set. All its vertices remain in $U_i(t)$. The source endpoint belongs to a connected $S_j(s)$ mapped into $S_i(t)$, proving the claim. The total number $k$ of components is consequently at most two.

Attach an auxiliary color from $\{1,\dots,N\}$ at every target state of type in $U_0(t)\cup U_1(t)$. On edges within either set require the colors to agree. Each fixed assignment then has exactly $N^k$ extensions. The identity has $k=2$. Divide by $N^2$ and let $N\to\infty$. This restricts \eqref{eq:inv} to records with exactly two components, each containing precisely one source set. Denote the component containing $S_j(s)$ by $K_j$. The same geodesic argument gives
\begin{equation}\label{eq:contain}
                             K_j\subseteq U_j(s).
\end{equation}
Indeed, if the other source set were at least as close to a vertex of $K_j$, a nearest path to it would put both source sets in the same component.

\paragraph{Prescribing the contents of each component.}
For $K=K_j$ mapping into $U_i(t)$, form a vector $v(K)$ indexed by target vertices and target edges. Count vertices in $K$ of each type, and count edges having at least one endpoint in $K$ of each edge type, counting each edge once. Its desired value $v_i$ has a one at each vertex of $U_i(t)$ and each edge incident with $U_i(t)$, and zeros elsewhere.

We claim that \eqref{eq:inv} remains valid after requiring $v(K_j)=v_i$ at both marks, where $i$ is the image type of the mark. Here it matters that the inequality holds for \emph{all} finite typed targets and \emph{signed} observables. Choose a finite auxiliary label set and positive vectors $x_\ell$ indexed by the coordinates of $v$. Give states over the strict regions a label $\ell$ constant across each internal edge as before. Multiply their vertex activities by the corresponding vertex coordinate of $x_\ell$. Multiply the weight of each edge incident with a strict region by its edge coordinate of $x_\ell$, using the label of the endpoint in the region. This is unambiguous. An internal edge has equal labels and no edge joins the two target regions. In the source no edge joins $K_0$ to $K_1$, by the definition of components and the absence of edges between the target regions.

At a marked state of type $a_i$ multiply $g$ by a real coefficient $c_{i,\ell}$. Summing the new labels for a fixed old assignment multiplies its summand by the product, over the two components, of
\[
                      \sum_\ell c_{i,\ell}\,x_\ell^{v(K_j)} .
\]
The possible exponents form a finite set, to which we may add $v_0,v_1$. Distinct monomials are linearly independent on the positive orthant, so their evaluation vectors span the full space on that finite set. Thus a common finite list of evaluation points and two coefficient lists make the displayed sum exactly $\mathbf 1_{v(K_j)=v_i}$ for each $i$. In a diagonal record the two marks use the same coefficient list. Their labels are still summed independently because the components are distinct. This proves the claim for an arbitrary underlying target and observable. The identity survives. In every surviving record $f$ maps $K_j$ isomorphically onto $U_i(t)$: there is exactly one preimage in $K_j$ for each of its vertices, and every internal edge occurs. We also retain the exact counts of edges from $K_j$ to its exterior.

\paragraph{Selecting the sizes.}
Among the pairs maximizing $B$, keep those maximizing
\[
                        T(s)=|U_0(s)|+|U_1(s)|.
\]
Fix such a target $t$. The two diagonal types exist in the restricted positive sum because its identity survives. A record of diagonal type $i$ gives, by \eqref{eq:contain},
\[
                  2|U_i(t)|=|K_0|+|K_1|\le T(s)\le T(t).
\]
Applying this for both $i$ shows $|U_0(t)|=|U_1(t)|$. For every surviving diagonal or mixed record we now have $|K_0|+|K_1|=T(t)$. Thus its source is itself a size maximizer and \eqref{eq:contain} is equality on each side. We have recovered the initial invariant with $\cP$ the new maximizers and $S_i(s)$ replaced by $U_i(s)$. The stronger statement about boundary-edge counts holds in this positive sum as well.

\subsection{The fixed boundary and the fold}
Repeat the enlargement. Initially the sum of the two set sizes is two for every pair. After each round it has the same value for all surviving pairs. These values are nondecreasing integers bounded by $|V(H)|$. At some round the value is unchanged. For a surviving target of that round each of its two sets is unchanged individually, since each contains its former set. Write $X,Y$ for its two sets. Thus every vertex outside $X\cup Y$ is at equal distance from $X$ and $Y$. In particular the two sets have the same external neighborhood
\[
                 J=N_H(X)\setminus X=N_H(Y)\setminus Y,
\]
using also the absence of edges from $X$ to $Y$.

Every remaining record hits every vertex of $J$. Indeed, each of its two components realizes every target edge incident to its image side, and each vertex of $J$ is adjacent to both sides. Give all target vertices in $J$ an extra activity $\varepsilon$. The exponent in any record is at least $|J|$ and it is exactly $|J|$ for the identity. Extract the coefficient at this minimum. Positivity again supplies a diagonal record of type $0$. For its map $f$, each $t'\in J$ has exactly one preimage in $H$.

The two components $K_0,K_1$ of $H[f^{-1}(X)]$ map isomorphically to $X$. Match their vertices having the same image under $f$. If $x\in X$ is adjacent to $t'\in J$, both components contain a source edge of type $xt'$. These edges go to the very same outside vertex, the unique preimage of $t'$. Conversely, every source edge leaving either component has an image of this form: an adjacent vertex mapping into $X$ would belong to the same component. Thus matched vertices in the two copies have identical neighbors outside the copies. Exchanging the copies by the matching and fixing their complement pointwise is a part-preserving automorphism. Its moved set consists of the two connected copies, with no edges between them. It is an atomic fold involution and it interchanges the marked vertices $u_0\in C$ and $u_1\in D$. This proves Proposition~\ref{prop:cross}. If $\Fold(H)$ had more than one orbit on $L$, one orbit and its complement would be a partition that no fold crosses. Thus $\Fold(H)$ is transitive on $L$. Exchanging the two parts gives the same conclusion on $R$. Combining this implication with the equivalences in Section~\ref{sec:prelim} proves Theorem~\ref{thm:weak}.

\section{Stable transitivity on twelve vertices}\label{sec:counter}

There are two ways to read a sequence of involutions. In the group action one follows a chosen edge and can use the involutions in any order. In a collapsing word the same sequence of oriented maps must send \emph{every} edge to the same place. For stable involutions this distinction already appears on the six-cycle after a one-sided enlargement.

\paragraph{The graph.}
Let $T$ have left vertices $\ell_{i,a}$ and right vertices $r_j$, where $i,j,a\in\{1,2,3\}$. Join $\ell_{i,a}$ to $r_j$ exactly when $i\ne j$. Write $L_i=\{\ell_{i,1},\ell_{i,2},\ell_{i,3}\}$. Identifying each $L_i$ gives back $C_6$. Thus $T$ is connected and has twelve vertices and eighteen edges. This enlargement occurs in the preceding paper as an example where the group of all folds need not be a Coxeter group~\cite{R}.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.17cm,y=.91cm,every node/.style={font=\small},lpt/.style={circle,fill=black,inner sep=2.1pt},rpt/.style={circle,fill=white,draw=black,inner sep=2.6pt}]
 \fill[mistblue,rounded corners=4pt] (-3.12,-1.60) rectangle (-1.19,1.29);
 \fill[mistorange,rounded corners=4pt] (1.19,-1.60) rectangle (3.12,1.29);
 \draw[densely dashed,gray] (0,-1.63)--(0,1.79);
 \coordinate (r1) at (1.57,-1.27); \coordinate (r2) at (-1.57,-1.27); \coordinate (r3) at (0,1.56);
 \foreach \i/\x/\top in {1/-2.74/1.05,2/2.74/1.05,3/0/-0.04}{
  \foreach \a in {1,2,3}{\coordinate (l\i\a) at (\x,{\top-(\a-1)*.48});}}
 \foreach \i in {1,2,3}{\foreach \a in {1,2,3}{\foreach \j in {1,2,3}{
  \ifnum\i=\j\else\draw[black!72] (l\i\a)--(r\j);\fi}}}
 \foreach \i in {1,2,3}{\foreach \a in {1,2,3}{\node[lpt] at (l\i\a) {};}}
 \foreach \i in {1,2,3}{\node[rpt] at (r\i) {};}
 \node[left] at (-2.83,.56) {$L_1$};\node[right] at (2.83,.56) {$L_2$};
 \node[below,fill=white,inner sep=1pt] at (0,-1.10) {$L_3$};
 \node[below] at (r1) {$r_1$};\node[below] at (r2) {$r_2$};
 \node[above,fill=white,inner sep=1pt] at (0,1.65) {$r_3$};
\end{tikzpicture}
\caption{A stable involution exchanging names $1$ and $2$. The fixed vertices $L_3\cup\{r_3\}$ lie on the dashed line and span no edge. Any bijection between the three clones in $L_1$ and the three clones in $L_2$ gives a choice of involution.}\label{fig:triple}
\end{figure}

For any transposition $(i\ k)$, exchange the corresponding right vertices and use any matching to exchange $L_i$ with $L_k$. If $j$ is the third name, the fixed set $L_j\cup\{r_j\}$ is independent. The open halves are $L_i\cup\{r_k\}$ and $L_k\cup\{r_i\}$. Thus every choice of matching gives a stable cut involution. Matching equal clone labels generates the natural $S_3$ action, transitive on the ordered pairs of different names. At a fixed ordered pair, use two lifts of the same transposition in succession. The second matching can send the intermediate clone to any desired clone over its original name. The resulting group is transitive on all eighteen edges.

\paragraph{Two kernels.}
Give the two row states equal masses. Give three column states masses proportional to $1,1,z$ with $z=1/100$. On these spaces take the two matrices $A=W(-3/8)$ and $B=W(-1/8)$ from the affine family
\[
 W(u)=\begin{pmatrix}1&1&u\\0&1&1-u\end{pmatrix},
 \qquad \frac{A+B}{2}=W(-1/4).
\]
Why do three column states suffice? Fix their values on the three right vertices. Integrating a clone in $L_i$ then gives half the scalar product of the two columns seen by that clone. There are three independent clones with those same neighbours. With $g_{ij}$ the unnormalized scalar product of columns $i,j$ and $w=(1,1,z)$, this gives
\begin{equation}\label{ce:density}
 t_T(W(u))=\frac{F(u)}{2^9(2+z)^3},\qquad
 F(u)=\sum_{i,j,k=1}^3 w_iw_jw_k\,(g_{ij}g_{jk}g_{ki})^3 .
\end{equation}
Put $d=u^2+(1-u)^2$. The rows of the Gram matrix are $(1,1,u)$, $(1,2,1)$ and $(u,1,d)$. Grouping terms by the number of occurrences of the rare column state yields
\[
 F(u)=540+3z(u^6+2u^3+8)+3z^2d^3(u^6+1)+z^3d^9.
\]
The cubic in the first-order term is what allows the negative entries to matter. In fact the coefficient of $z$ in the midpoint defect $2F(-1/4)-F(-3/8)-F(-1/8)$ is $17529/131072>0$. At the specified $z$ all three values are positive and direct substitution gives
\[
 2F(-1/4)-F(-3/8)-F(-1/8)
       =\frac{5636346494728619}{17592186044416000000}>0.
\]
For symmetric graphons, Lee and Sch\"ulke characterized weak norming by convexity of the density and norming by strict convexity of the signed density~\cite[Theorem~1.5]{LSCH}. Here the elementary necessary condition suffices. If $N_T$ satisfied the triangle inequality, positive homogeneity would imply convexity. The increasing convex function $s\mapsto s^{18}$ on $s\ge0$ would then make $N_T^{18}=|t_T|$ convex as well. The strict midpoint inequality above gives the contradiction. In particular $N_T(A+B)>N_T(A)+N_T(B)$.

\paragraph{Symmetric kernels.}
The same example tests the symmetric-kernel convention in Conlon and Lee's conjecture. Use two blocks of total masses $a=100/101$ and $b=1/101$, with the row and column conditional laws above. Insert $W(u)$ and $W(u)^{\mathsf T}$ in the two off-diagonal blocks and zero in both diagonal blocks. Because $T$ is connected, its density divided by $a^9b^3$ is
\[
                t_T(W(u))+(b/a)^6 t_{T^{\mathsf T}}(W(u)).
\]
On the three kernels, $|t_{T^{\mathsf T}}|\le (3/2)^{18}<1500$. The perturbation to the midpoint defect is at most $4\cdot1500\cdot10^{-12}$. By~\eqref{ce:density}, the defect before perturbation is greater than $(3/10^4)/(2^9\,3^3)$, and each density exceeds $540/(2^9\,3^3)$. Positivity and the strict midpoint violation therefore persist. Intervals of the five stated masses realize these as symmetric step kernels on $[0,1]^2$. This proves Theorem~\ref{thm:counter} independently of the signed characterization.

\section{Stable folds and real graph norms}\label{sec:signed}

For a bigraph $H$ with $m\ge1$ edges, write
\[
                 N_H(W)=|t_H(W)|^{1/m}.
\]
Here the entries of $W$ can have either sign. A cut involution is \emph{stable} if its fixed vertices form an independent set. This allows one to apply Cauchy--Schwarz to the two open halves even when the edge kernels take negative values. Conlon and Lee proved that a stable percolating sequence, together with edge transitivity under stable involutions, suffices for the seminorm property~\cite[Theorem~3.4]{CL}. The new direction of Theorem~\ref{thm:signed} constructs a sequence of stable folds from the triangle inequality. We first explain the analytic implication and then give the structural criterion that produces the sequence.

\subsection{A stable word gives a seminorm}

Write $D((W_e)_{e\in E})$ for the integral with kernel $W_e$ on edge $e$. Real decorated H\"older is the inequality
\begin{equation}
       |D((W_e)_{e\in E})|\leq \prod_{e\in E} N_H(W_e).
       \label{sg:holder}
\end{equation}
Hatami's theorem identifies this property with the seminorm property~\cite[Theorem~2.8]{HAT}. The following argument explains why the fixed set in the combinatorial statement must be independent.

\begin{lemma}\label{sg:stable-implies-holder}
A collapsing word of stable folds implies \eqref{sg:holder} on all pairs of probability spaces.
\end{lemma}
\begin{proof}
For one stable involution, condition on the variables of the fixed vertices. Every edge belongs to one of the two halves, with a boundary vertex allowed as an endpoint. Given the boundary variables, integration in the interiors factors, and the original density takes the form $\int A B$. The two orientations $b_+,b_-$ of the fold copy the decorations from either half onto the other. Their integrals are $\int A^2$ and $\int B^2$. With $(W\circ b)_e=W_{b(e)}$, Cauchy--Schwarz gives
\[
              |D(W)|\leq |D(W\circ b_+)|^{1/2}
                            |D(W\circ b_-)|^{1/2}.
\]

Let $\ell$ be the length of a stable collapsing word. The case $\ell=0$ has one edge. Otherwise divide each $W_e$ by $N_H(W_e)+\varepsilon$, so every monochromatic integral has absolute value at most one. The finitely many integrals obtained by redistributing these kernels on $E$ are bounded in absolute value by some $M\ge1$. Iterate the displayed inequality over the $\ell$ involutions in the order that pulls decorations back along the collapsing map. Of the $2^\ell$ branches, at least one copies a single decoration onto the entire graph, whatever the starting decorations. Monochromatic leaves remain monochromatic. After $k$ repetitions the total weight of the other leaves is at most $(1-2^{-\ell})^k$, and the geometric-mean bound is at most $M^{(1-2^{-\ell})^k}$. Let $k\to\infty$, undo the normalization and let $\varepsilon\downarrow0$. This proves \eqref{sg:holder}. Multilinearity and the binomial expansion then give the triangle inequality.
\end{proof}

\begin{lemma}\label{sg:paths}
If $N_H$ is a seminorm and $H$ contains a simple three-edge path, then $N_H$ is a norm modulo equality almost everywhere. For connected $H$ without a three-edge path, $N_H$ is a seminorm precisely when $H$ is a single edge or a star with an even number of leaves. None of these stars gives a norm on all kernels.
\end{lemma}
\begin{proof}
Place $W$ on the middle edge of the path. On its two outer edges place the indicators of measurable sets $S,T$, each depending only on the vertex shared with the middle edge, and use $1$ elsewhere. If $N_H(W)=0$, \eqref{sg:holder} forces $\int_{S\times T}W=0$ for every rectangle. The signed measure with density $W$ therefore vanishes on the product sigma-algebra and $W=0$ almost everywhere.

A connected simple bigraph with an edge and no such path is a star. On a star with $d$ leaves the functional is $|\int h^d|^{1/d}$, where $h$ is the conditional mean of $W$ over a leaf variable. For $d=1$ this is the absolute mean, and for even $d$ it is the $L^d$ norm of the marginal. Both vanish on nonzero kernels with zero marginal. For odd $d\ge3$, the two marginals $(1,-1,0)$ and $(0,2,-2)$ on three equiprobable atoms both give zero. Their sum gives $| (2-2^d)/3 |^{1/d}>0$. A single edge is collapsed by the empty word. For even $d$, use a perfect matching of the leaves containing two currently surviving leaves and fold this pair to one. Repeating collapses the star. For odd $d>1$ every involution fixes a leaf and the center, hence fixes an edge.
\end{proof}

\subsection{Which reflections lift?}

Identify vertices in the same part whenever they have the same neighborhood. The resulting graph $G$ is \emph{twin-free}. An edge between two classes gives all possible edges between their members. Thus, when the class sizes are constant within each part, $H$ is the blow-up $G(p,q)$ with $p$ copies of each left vertex and $q$ of each right vertex. The \emph{fibre} over a vertex is its set of copies.

For a cut involution $t$ of $G$, write $Z_t$ for its fixed set. A fixed vertex is \emph{active} if it has a moved neighbor, and \emph{passive} otherwise. These terms describe activity at the boundary of the fold. They give a direct test for lifting the fold to $H$.

\begin{lemma}[A specified stable lift]\label{sg:wall}
Let $H=G(p,q)$ with all vertices used. A cut involution $t$ of $G$ has a stable lift precisely when there is a set $P\subseteq Z_t$ with both of the following properties.
\begin{enumerate}
\item Each edge of $G[Z_t]$ has exactly one endpoint in $P$.
\item Each member of $P$ is passive and its fibre has even size.
\end{enumerate}
Either prescribed orientation of $t$ can be lifted.
\end{lemma}
\begin{proof}
In a stable lift let $P$ consist of those fixed types with a moved copy. If two copies of $v\in P$ are exchanged, they lie on opposite open sides. Every copy of each neighbor is adjacent to both, so it lies on the wall. Now a fixed copy of $v$ would give a fixed edge. Its entire fibre must therefore be paired. This proves the parity and passivity assertions and shows that two members of $P$ cannot be adjacent. If neither end of a fixed edge belonged to $P$, all edges above it would be fixed.

Conversely, label the copies in each part by the same set of $p$ or $q$ labels. Over moved types act by $t$ keeping labels. Pair the copies of each member of $P$ by a perfect matching and fix the remaining fibres over $Z_t$ pointwise. Each internally exchanged pair has only fixed neighbors. Put the two members of such a pair on opposite open sides and lift the original sides over moved types. The first condition makes the fixed set independent. These choices work for either orientation on the base.
\end{proof}

Call an atom of $G$ \emph{eligible} for $p,q$ if it passes Lemma~\ref{sg:wall}. Recall that an atom exchanges exactly two connected components of the graph induced by its moved vertices. Eligibility is a property of the uncoloured graph and the two integers. In a connected component of $G[Z_t]$ containing an edge, the first condition forces $P$ to choose exactly one of the two vertex classes of that component. Hence the test only needs components, neighborhoods and parity.

\begin{theorem}[Criterion on the twin-free quotient]\label{sg:criterion}
Let $H$ be a connected bigraph with at least one edge, and let $G$ be its twin-free quotient. The following are equivalent.
\begin{enumerate}
\item $N_H$ is a seminorm.
\item $H=G(p,q)$ with each of $p,q$ either one or even, and the eligible atoms of $G$ generate a group transitive on each of its two vertex parts.
\item A word of stable folds of $H$ takes all its edges to one edge.
\end{enumerate}
In the second condition, transitivity on the two parts is equivalent to transitivity on edges.
\end{theorem}

\begin{proof}[Proof that the quotient criterion supplies a word]
Write $U$ for the group generated by the eligible atoms. The case $G=K_{1,1}$ only needs the matching folds on the two sets of labels described below. Otherwise, part-transitivity of $U$ makes the full fold group of $G$ part-transitive. The intrinsic presentation of~\cite[Theorem~B.3]{R} realizes $G$ as the orbits of two points in a common closed chamber for the finite real reflection group $W=\operatorname{Fold}(G)$. An edge consists of the simultaneous images of the two points. The reflections of $W$ are precisely the atoms of $G$.

The eligible mirrors are invariant under conjugation by $W$. They are exactly the reflections of $U$. To see this, take a Coxeter generating set for the finite reflection group $U$. Its abelianization has one independent generator of order two for each conjugacy class of simple reflections, since the Coxeter relations identify generators in the abelianization exactly along odd bonds. Every reflection is conjugate to a simple one. A conjugation-invariant generating set of reflections must meet every one of these classes, hence contain all of them.

Choose a closed $U$-chamber containing the original closed $W$-chamber. Every edge lies in some closed $U$-chamber because it lies in a closed $W$-chamber. After moving this chamber to the chosen one, both endpoints are the unique chamber representatives of their $U$-orbits. Part-transitivity therefore implies edge-transitivity. The reverse implication holds since all vertices are used.

Orient the simple reflections of $U$ toward the chosen chamber. These oriented maps send points into the chamber by a common finite word. Indeed, choose an interior vector $h$ there and repeat a fixed list of all simple folds. Each effective move of a point strictly increases its inner product with $h$. Each vertex orbit is finite, and a point outside the closed chamber violates one of the defining simple inequalities. Thus after finitely many sweeps all vertices are in the chamber. The resulting map sends every edge to the base incidence. Lift each step by Lemma~\ref{sg:wall}. Above that incidence only the two copy labels remain. On an even side choose a perfect matching of all labels pairing two survivors, use it in every fibre of that side, and fix the opposite part pointwise. The resulting stable fold reduces the number of surviving labels on that side. Repeat on each even side to get a single edge.
\end{proof}

\subsection{How a real norm forces eligible reflections}

Assume now that $N_H$ is a seminorm and that $H$ contains a three-edge path. Lemma~\ref{sg:paths} gives a norm. Restricting \eqref{sg:holder} to nonnegative decorations gives weak norming, so Theorem~\ref{thm:weak} applies. For the signs we use a theorem of Lee and Sidorenko~\cite[Theorems~1.1 and~4.3 and Corollary~4.9]{LS}. There is a signing $\alpha:E(H)\to\{1,-1\}$ for which the complex homomorphism integral uses $F$ on positive edges and $\overline F$ on negative edges and satisfies decorated H\"older. The group of automorphisms preserving or globally reversing $\alpha$ is edge-transitive. In particular all twin fibres in a given part have the same size.

\begin{lemma}[Parity of a twin class]\label{sg:parity}
In a twin class of size greater than one, the signed rows of $\alpha$ consist of two opposite rows with equal multiplicities. The same holds for columns. In particular $p$ and $q$ are each one or even.
\end{lemma}
\begin{proof}
Let $A_\alpha$ be the signed incidence matrix, with zero off the edge set. Choose a prime $s>2$ larger than every degree on the right. Give each left vertex an independent $X\in\mathbb F_s$ which is one with probability $z$ and zero otherwise. Give each right vertex an independent uniform character $Y$ of the additive group of $\mathbb F_s$. Test complex H\"older with $F(X,Y)=Y(X)$. For any signing $\beta$, on edge $e$ use $F(\alpha(e)\beta(e)X,Y)$. Its monochromatic norm is unchanged, since the sign in the argument can be moved to the uniform character variable. Averaging the characters first now gives
\[
         \Pr(A_\beta^{\mathsf T}X=0)\leq
         \Pr(A_\alpha^{\mathsf T}X=0).
\]
The contribution from the empty set of occupied left vertices is the same on both sides. A singleton is impossible, since every row is nonzero. Dividing their difference by $z^2$ and letting $z\downarrow0$ proves that $A_\alpha$ has at least as many opposite row pairs as any competitor $A_\beta$.

Opposite rows must be twins. In a twin class of size $d$, the graph of opposite pairs is a disjoint union of complete bipartite graphs and isolated vertices. It has at most $\lfloor d^2/4\rfloor$ edges, attained for $d>1$ precisely by two opposite profiles in the two most balanced sizes. A single competitor attains all these maxima simultaneously by choosing its rows independently. Every class of $A_\alpha$ therefore attains its maximum. The setwise stabilizer of a twin class in the global sign symmetries is transitive on its members and permutes its profile classes. Thus their sizes agree. Interchanging parts proves the column assertion.
\end{proof}

For the twelve-vertex graph of Section~\ref{sec:counter}, the triples above the three vertices of $C_6$ are maximal twin classes. Lemma~\ref{sg:parity} thus identifies the structural obstruction underlying the two-matrix witness.

The next lemma is the only place where the argument uses the finite Coxeter types. Its proof is in Appendix~\ref{sec:signed-app}.
\begin{lemma}[Selecting the base reflections]\label{sg:selection}
Let $G$ be connected and twin-free with more than one edge. Suppose $G(p,q)$ admits a complex-norming signing. The atoms of $G$ eligible for $p,q$ generate an edge-transitive group.
\end{lemma}

\begin{proof}[Completion of Theorems~\ref{thm:signed} and~\ref{sg:criterion}]
For a graph with a three-edge path the size and orbit requirements in the quotient criterion follow from Lemmas~\ref{sg:parity} and~\ref{sg:selection}. When the quotient is a single edge its singleton parts are already transitive. For stars, the quotient is also a single edge and the size requirement gives exactly the cases in Lemma~\ref{sg:paths}. The construction above proves that the criterion supplies a stable collapsing word. Lemma~\ref{sg:stable-implies-holder} closes the cycle of implications, and Lemma~\ref{sg:paths} gives the additional condition for definiteness.
\end{proof}

For $p=q=1$ the wall test has a simple geometric interpretation. Every eligible reflection acts without fixed edges. The chamber construction for $U$ presents the graph by two standard parabolics, and the stabilizer of the base edge is their intersection. A nontrivial standard parabolic contains a simple reflection, so the intersection must be trivial. Conversely, a presentation with trivial common parabolic has no reflection fixing an edge. Its chamber folds are all stable. Thus a twin-free connected bigraph with a three-edge path is norming exactly when it has such a presentation. In particular, allowing twins changes the reflection criterion even when the analytic definition is unchanged.

\section{Recognizing graph norms in polynomial time}\label{sec:algorithm}

Given an edge list, how do we find a fold? One could delete a candidate wall and ask whether two components of its complement are isomorphic, with their neighbours on the wall prescribed. This gives the reduction to graph isomorphism in~\cite[Theorem~1.2]{R}. We instead recover the action on vertices. The Laplacian first determines a quotient on which each visible fold is a reflection. One edge of the quotient then supplies all the labels needed to recover the part of the graph that the quotient lost.

We prove Theorem~\ref{thm:algorithm}. All isomorphisms in this section preserve the named parts. Delete isolated vertices, whose integration contributes a factor of one, and assume at least one edge remains. We first treat a connected input $H$. Call a bigraph \emph{thin} if different vertices in the same part have different open neighbourhoods. Identify vertices with equal neighbourhoods to form a thin quotient $G$. Theorem~\ref{thm:weak} implies transitivity on each part of a positive input, so all twin classes in a given part have the same size. Reject if this test fails. Otherwise write $H=G(p,q)$ for the uniform enlargement by $p$ and $q$ copies. By the uniform-twin fold theorem~\cite[Corollary~B.6]{R}, $H$ cut-percolates exactly when $G$ does. The signed test will also use $p,q$.

\subsection{Reading a reflection and recovering an edge fibre}

For a connected thin graph $G$, let $L$ be its combinatorial Laplacian, $\lambda$ its smallest positive eigenvalue, and $P$ the orthogonal projector onto the $\lambda$-eigenspace in $\mathbb R^{V(G)}$. Associate to vertex $v$ the point $z_v=P\mathbf e_v$. Identify vertices in the same part having the same point, and give the quotient $Q$ precisely the incidences realized in $G$. Denote the projection by $\pi$.

We recall the spectral facts used below. If $G$ is weakly norming and has more than one edge, then $Q$ has at least two edges. Every atom of $G$ acts on the points either as the identity or as an orthogonal reflection. In the latter case its fixed vertices are exactly the inverse image of its mirror, and no edge crosses the mirror. The visible reflections act transitively on both parts of $Q$. Furthermore,
\begin{equation}\label{alg:split}
                         G \simeq Q\otimes F
\end{equation}
over $\pi$, where $F$ is the incidence between the two full vertex fibres above any one edge of $Q$. Here the tensor product uses the product of the two left parts, the product of the two right parts, and coordinatewise incidence. Both factors are connected and weakly norming. These assertions follow from Theorem~\ref{thm:weak} and the spectral splitting and inheritance theorems~\cite[Lemma~3.1 and Theorems~3.4, 3.6 and~3.10]{R}. Both factors are thin, since equal neighbourhoods in a factor would give equal neighbourhoods in the product.

Two tests make these structural facts algorithmic. For the first, choose two distinct points $z_u,z_v$ in the same part of $Q$. Try the reflection with normal $d=z_u-z_v$ and mirror through the origin. Test whether it permutes each part of the point set and whether the induced vertex map is a graph automorphism. On the vertices it moves, run a component search. Keep the map if there are precisely two components and it interchanges them. Repeat for all such pairs, discarding duplicate permutations. This gives a list $\mathcal A_Q$ of actual atoms, on any input. If a linear reflection acts nontrivially on the points, it exchanges some same-part pair, and the difference of that pair is perpendicular to its mirror. Thus at most $|V(Q)|^2$ trials suffice.

For the second test, a product as in~\eqref{alg:split} amounts to labelling each fibre with the corresponding part of $F$ so that every incidence above an edge of $Q$ becomes a copy of the incidence of $F$. The following observation avoids a search over bijections.

\begin{lemma}[Labels from one edge]\label{alg:anchor}
Let a map $\pi:G\to Q$ of connected bigraphs be surjective on vertices and edges. Choose $xy\in E(Q)$, and let $F$ be the subgraph on $\pi^{-1}(x)\cup\pi^{-1}(y)$. If $F$ is thin and connected, one can decide in polynomial time whether~\eqref{alg:split} holds over $\pi$. When it holds, the product labels can be chosen to be the identity on both chosen fibres. With this normalization they are unique.
\end{lemma}
\begin{proof}
Any product labelling restricts on $xy$ to an automorphism of this particular $F$. Composing all labels with its inverse gives the normalization. Suppose the fibre above $u$ is already labelled and $uv$ is an edge of $Q$. For $a\in\pi^{-1}(v)$ take the labels of all neighbours of $a$ in $\pi^{-1}(u)$. This set is the entire neighbourhood of at most one vertex of the appropriate part of $F$, by thinness. It prescribes the label of $a$.

Traverse $Q$ from the anchor edge. At each step require a label for every vertex and a bijection on the new fibre. When the fibre already has labels, compare the newly forced labels with the old ones. Test every edge, including those that close a cycle. Success certifies the required isomorphism: the checks give the correct incidences above every base edge, and no incidence lies above a nonedge. Each operation compares finite sets of vertices or labels.
\end{proof}

\begin{lemma}[The complete atom list]\label{alg:all}
If $G$ is connected, thin and weakly norming, with more than one edge, then $\mathcal A_Q$ is the set of all atoms of $Q$. In the product labels, the atoms of $G$ are precisely the permutations $s\times1$ for $s\in\mathcal A_Q$ and $1\times t$ for $t$ an atom of $F$.
\end{lemma}
\begin{proof}
In a thin graph, a moved vertex of an involution has a moved neighbour: otherwise its mate has the same neighbourhood. In particular each moved component of an atom contains an edge. Such a component stays connected when tensored with the connected spectator factor. Indeed, a walk between corresponding endpoints in the two factors has the same parity in both, and backtracking on an incident edge equalizes the two lengths. Thus every factor atom lifts to a product atom. For an atom of $Q$, this lift moves a point of $Q$ and is therefore a reflection in the spectral representation of $G$. It occurs among the trials.

Conversely, an atom $f$ of $G$ acts orthogonally on the eigenspace and hence gives a permutation $r$ of $Q$. In product coordinates write $f(u,a)=(ru,s_u(a))$. For adjacent $u,v$, the two fibre permutations give an automorphism of $F$. In a thin graph an automorphism on one part determines it on the other, again by neighbourhoods. Connectivity of $Q$ now shows that all fibre permutations come from a single automorphism $s$ of $F$. If $r=1$, the moved components upstairs are exactly the products of $Q$ with the moved components of $s$, by the walk argument. Hence $s$ is an atom. If $r\ne1$, the two open sides of its mirror are nonempty and no edge crosses between them. Connectivity supplies a vertex on the mirror. The spectral fixed-vertex property fixes the entire fibre there pointwise, forcing $s$ to fix a whole part of $F$, hence to be the identity. The same walk argument now shows that $r$ is an atom of $Q$.
\end{proof}

\subsection{The decision procedure}

Apply the following recursion to the thin connected input.
\begin{enumerate}
\item On a single edge return success and the empty list. Otherwise check that degrees are constant within each part. Form $Q$ and $\mathcal A_Q$. Require $Q$ to be thin and to have at least two edges.
\item On each part of $Q$ join $x$ to $s(x)$ for each $s\in\mathcal A_Q$. Require each of the two resulting graphs to be connected. This is the orbit test for the subgroup generated by the listed involutions.
\item Choose an edge of $Q$, construct $F$, and require thinness, connectivity and the product labelling of Lemma~\ref{alg:anchor}. Recurse once, on $F$. On success return the two lists lifted as in Lemma~\ref{alg:all}. A failed test rejects the input.
\end{enumerate}
Every positive input passes by spectral splitting and Lemma~\ref{alg:all}. Conversely, at a successful stage $Q$ has genuine folds generating transitive actions on both parts, so Theorem~\ref{thm:weak} applies to $Q$. By induction it applies to $F$. Their tensor product cut-percolates: lift a collapsing word in each factor by letting its involutions act identically on the spectator, then concatenate the two words. The verified product labelling therefore certifies weak norming of $G$. This soundness argument uses no assertion about the spectral geometry of a negative input. Each recursive call made after the initial call has at most half as many edges as its parent, by~\eqref{alg:split}. There are at most $1+\lfloor\log_2|E(G)|\rfloor$ calls.

For the signed test first require weak norming. Indeed, on nonnegative kernels the signed seminorm gives the weak triangle inequality, and monotonicity extends it to absolute values of general kernels. For definiteness, a kernel which is nonzero on a set of positive measure has a positive-measure superlevel set $S$ for its absolute value. Writing $a,b$ for the two part sizes, $t_H(\mathbf{1}_S)\ge t_{K_{a,b}}(\mathbf{1}_S)>0$, the final inequality following by two applications of Jensen. Now apply the twin-quotient criterion of Theorem~\ref{sg:criterion}, using the \emph{complete} atom list just obtained. Require each of $p,q$ to be one or even. For each atom take the induced graph of its fixed vertices. In every component of this graph containing an edge, one of its two parts must consist entirely of vertices with even fibre size and no moved neighbour. These are the only two choices: a set containing exactly one endpoint of every edge is a colour class in each nontrivial connected component. Isolated fixed vertices impose no edge constraint. Keep the atoms that pass, and apply the two orbit tests to their permutations of $G$. For a one-edge quotient the two singleton orbits pass automatically. In particular a star with $d$ leaves passes precisely for $d=1$ or even $d$, as in the star calculation in the proof of Theorem~\ref{thm:signed}. This decides the signed seminorm. For a norm also check that some edge of $H$ has both endpoint degrees at least two, equivalently that $H$ contains a simple three-edge path.

\paragraph{An example where the consistency check matters.}
Take $C_{10}\otimes C_6$ and use the projection onto $C_{10}$. Each edge fibre is $C_6$ on two sets of three labels~\cite[Example~3.8]{R}. In a second graph, modify just one edge fibre by interchanging two of its right labels in that incidence block. All ten blocks remain individually isomorphic to $C_6$. The Fiedler quotient of both graphs is $C_{10}$. To see this, split the vertex functions into the fibre-constant subspace and its orthogonal complement. On constants the adjacency operator is twice that of $C_{10}$. On the complement each $C_6$ incidence block has operator norm one, also after the relabelling: after ordering the two parts its matrix is the all-ones matrix minus a permutation matrix. Each fibre has two neighbours, so the norm of the full adjacency operator on this subspace is at most two. The second adjacency eigenvalue on the fibre-constant subspace is $4\cos(\pi/5)>2$; its sine and cosine coordinates distinguish the cycle vertices. Both graphs are $4$-regular, proving the assertion for the Laplacian.

For the original graph the recursion finds five atoms on $C_{10}$ and three on $C_6$. For the modified graph, normalize the labels on an unchanged edge. All unchanged blocks together form a path in the base meeting every vertex, so they force the original labels everywhere. At the modified block these labels fail the incidence test. The two graphs thus give different answers even though they share the same quotient and the same individual fibre graphs.

\subsection{Exact arithmetic, isomorphism and the tests}

Here is a bit implementation of the only real-linear-algebra step. Put $n=|V(G)|$ and let $h(T)$ be the squarefree part of the characteristic polynomial of $L$. Isolate $\lambda$ as the second distinct real root, with $0$ the first. Polynomial division in $\mathbb Q(\lambda)[T]$ gives
\[
             B=\left.\frac{h(T)}{T-\lambda}\right|_{T=L}
                        = h'(\lambda)P .
\]
The equality follows on every eigenspace of the symmetric matrix $L$. Equal columns give equal points. Write
\[
 D_{ij}=B_{ii}+B_{jj}-2B_{ij},\qquad a_i=B_{iu}-B_{iv}
\]
for a candidate normal $d=z_u-z_v\ne0$. A vertex $i$ is fixed exactly when $a_i=0$. For a moved vertex $i$ the required image $j$ in the same part is characterized by
\begin{equation}\label{alg:gram}
                a_j=-a_i,\qquad D_{uv}D_{ij}=(a_i-a_j)^2 .
\end{equation}
Indeed $P$ is the Gram matrix of the $z_i$. The second equality says that $z_i-z_j$ is parallel to $d$ by equality in Cauchy--Schwarz. The first then specifies the reflected point. The common scale $h'(\lambda)$ cancels, even when it is negative.

Integer characteristic polynomials, squarefree factorization and isolation of the real roots have deterministic polynomial bit algorithms~\cite{BPR}. Here $\deg h\le n$, all eigenvalues lie in $[0,2n]$, and the coefficients of $h$ and of each monic factor have $O(n\log(n+1))$ bits by expansion in roots. One may perform synthetic division and matrix evaluation using the powers $I,L,\ldots,L^{n-1}$, whose entries have the same polynomial bit bound. The resulting polynomials in $\lambda$ have polynomial size. To test equality at $\lambda$ one can take a gcd with $h$ and test for a root in its isolating interval, or reduce modulo the irreducible factor containing $\lambda$. Formula~\eqref{alg:gram} uses a bounded number of products per candidate vertex pair. In particular no accumulation of algebraic extension degrees occurs: each recursive stage starts with a new zero-one incidence graph. Together with the depth bound and the finite searches, this proves polynomial bit complexity.

For disconnected inputs we need a way to compare connected components which have passed the unsigned test. Each successful spectral stage supplies a complete isomorphism invariant as follows. The reflection group generated on $Q$ is faithful, its reflections are exactly $\mathcal A_Q$, and its chamber presentation recovers $Q$~\cite[Theorem~3.4 and Appendix~B]{R}. Choose a base edge $xy$. Order the points with $z_x,z_y$ first, where here the points are those of the current quotient. For every mirror choose the side containing the first point off that mirror. These choices orient a common chamber: a sum of the ordered points with successive coefficients $1,\varepsilon,\varepsilon^2,\ldots$ is in it for small enough $\varepsilon>0$. Its closure contains both endpoints since no edge crosses a mirror. All choices can be made directly from the two moved components of each atom.

A reflection $s$ is a simple generator for this chamber precisely when it carries the chosen open side of each mirror other than its own onto the chosen open side of the conjugate mirror~\cite{HUM}. On vertices this is an equality of two explicitly listed sets, because every mirror has a point strictly on either side. Compute the orders of products of distinct simple reflections by cycle decomposition of their permutations. This yields the labelled Coxeter diagram, on which we mark separately the nodes fixing $x$ and the nodes fixing $y$. Any two base edges are equivalent by the reflection group, and any two chambers containing the chosen edge are conjugate by its stabilizer. For the latter assertion take a point in the relative interior of the segment from $z_x$ to $z_y$: a mirror contains this point exactly when it contains both endpoints, and its point stabilizer is transitive on the chambers through it. Thus the marked diagram is independent of the choices. Conversely it recovers $Q$ as the coset bigraph for the two indicated standard parabolics. The diagram is a forest and its isomorphism type is computable in polynomial time by rooting each tree in turn and sorting its labelled child subtrees. Record this diagram, the recursive code for $F$, and the clone counts at the outermost stage. The Fiedler projection is equivariant under isomorphisms, and every choice of edge fibre in a successful split gives an isomorphic $F$. Equal codes therefore characterize isomorphism with the named parts preserved.

By the partite characterization in Theorem~\ref{thm:higher}, the chambers of a weakly norming input lie in a single orbit, so its edge-containing connected components are pairwise isomorphic as named bigraphs. Conversely, for $k$ copies of a single $J$, homomorphism densities factor as $t_{kJ}(W)=t_J(W)^k$, and both absolute roots equal the corresponding functionals of $J$. Hence one tests the components for weak norming, compares their codes, and then reads the relevant signed or unsigned answer on one representative. This completes the proof of Theorem~\ref{thm:algorithm}.

\paragraph{Verification.}
The supplied Python implementation uses exact integer and algebraic-number arithmetic. An independent test enumerated all part-preserving automorphisms and all choices of exchanged sides on the 71 connected bipartite graphs with two through seven vertices in the Graph Atlas~\cite{ATLAS}, using the \texttt{graph\_atlas\_g} data distributed with NetworkX. For each graph it tested whether each pair of edges could be merged by an ordinary, respectively stable, fold word. This pair test is sufficient because one can merge two edges of the current image repeatedly. Both decisions agreed throughout, and for positive thin inputs so did the complete atom lists. Further tests include unequal and repeated tensor factors, cycle twists as above, and point--pair incidences. The Lean theorem \texttt{Recognition.inputAccepted\_iff} verifies the connected unsigned decision criterion using exact real eigenspaces. The bit analysis concerns the mathematical algorithm with polynomial-time arithmetic primitives; the supplied Python program serves as an exact reference implementation.

\section{Partite hypergraphs}\label{sec:higher}

For \(r\geq 1\), let \(V_1,\ldots,V_r\) be disjoint named vertex parts,
and let \(E\) be a nonempty subset of \(V_1\times\cdots\times V_r\).
We call its members \emph{chambers} and discard unused vertices. For a chamber
\(e\), write \(e_i\) for its vertex in \(V_i\). Put an independent variable
\(X_v\) of law \(\mu_i\) at each \(v\in V_i\). The weak norm in
Theorem~\ref{thm:higher} is
\[
 \|W\|_{r(H)}
 =\left(\mathbb E\prod_{e\in E}
       |W(X_{e_1},\ldots,X_{e_r})|\right)^{1/|E|}.
\]
Here \(W\) is a bounded measurable kernel on the product of the \(r\)
probability spaces. There is no symmetry requirement on its arguments.
As in the bigraph case, the norm laws are taken modulo almost-everywhere
equality. Write \(t_H((U_e)_{e\in E})\) for the mixed density with
a kernel \(U_e\) at chamber \(e\). This is the positive-kernel case of
the mixed H\"older inequality for hypergraph pairs~\cite[Lemma~2.10(a)]{HH}.
In our notation, weak norming gives
\begin{equation}\label{hy:holder}
  t_H((U_e)_{e\in E})\leq\prod_{e\in E}\|U_e\|_{r(H)}
  \qquad (U_e\geq0).
\end{equation}
Indeed, normalize all the kernels to norm one. Their mixed density is
one term in the expansion of the density of their sum, which is at most
\(|E|^{|E|}\) by the triangle inequality. Replacing each kernel by its
\(k\)th tensor power preserves its norm and raises that term to the
\(k\)th power. Taking \(k\)th roots gives \eqref{hy:holder}.

An involution preserves each sort. It gives a fold when its moved vertices
can be divided into two exchanged sides with no chamber meeting both.
Its oriented map copies one side to the other and fixes the remaining
vertices. A reflection presentation consists of a finite Coxeter system
\((W_0,S)\) and sets \(I_1,\ldots,I_r\subseteq S\). Using \(W_I\) for a
standard parabolic of \(W_0\), the chambers are
\begin{equation}\label{hy:cosets}
             (wW_{I_1},\ldots,wW_{I_r})\qquad(w\in W_0).
\end{equation}
Two group elements give the same chamber precisely when they give the
same coset of \(W_{\cap_i I_i}\). We reserve the term \emph{fundamental
chamber} for a chamber of the real reflection arrangement.

The new feature in proving Theorem~\ref{thm:higher} is that fixing one
sort pointwise can leave considerable freedom on the other sorts. In a
simple bigraph such an automorphism can only permute twins on the opposite
side. In higher rank we will recover the required control by changing the
sorts. The coordinate partitions tell us which changes to make.

\subsection{Marked chambers and coordinate partitions}

Let \(P_i\) be the equivalence relation \(e_i=f_i\) on \(E\).
Order equivalence relations by refinement, write \(\bot\) for equality
and \(\top\) for the one-block relation. Their meet is intersection.
Two chambers are equivalent under \(P\vee Q\) when a chain of \(P\)- or
\(Q\)-steps joins them. Let \(L\) be the sublattice generated by the
\(P_i\), adjoining \(\bot,\top\). The Levi graph joins every chamber to
each of its vertices. For a connected simple system,
\(\bigwedge_i P_i=\bot\) and \(\bigvee_i P_i=\top\).

\begin{lemma}[A fold fixing a mark]\label{hy:marked}
Suppose the Levi graph is connected and \(H\) is weakly norming. Fix a
face \(a\), that is, a tuple of vertices on any subset of sorts that occurs
in some chamber. The folds fixing \(a\) pointwise act transitively on the
chambers containing it. The empty face is allowed.
\end{lemma}
\begin{proof}
Partition the chambers through \(a\) into two nonempty sets \(C,D\).
We explain how the two marked regions in the proof of
Proposition~\ref{prop:cross} can exchange
a chamber of \(C\) with one of \(D\). Give the Levi graph a finite weighted
target with nonnegative vertex activities and bonds. Use activity
\(b(z)\geq0\) for a state \(z\) at a chamber and bond
\(K_i(x_i,z)\geq0\) at its incidence of sort \(i\). For a real observable
\(g\) on chamber states use the kernel
\[
          U_s(x_1,\ldots,x_r)
          =\sum_z b(z)e^{s g(z)}\prod_i K_i(x_i,z).
\]
In the mixed density put \(U_s\) on \(C\) and \(U_t\) on its full
complement. The two-parameter H\"older argument of Section~\ref{sec:weak}
gives positivity of the weighted sum of \(g(z_e)g(z_f)\) over
\(e\in C,\ f\notin C\).

For each sort prescribed by \(a\), put an independent uniform sign on
every vertex of that sort. Add one sign of that sort to each adjacent
chamber state and require it to agree across their incidence. Multiply
each marked observable by the product of its added signs. On averaging,
a pair survives precisely when its two chambers agree on every prescribed
sort. The surviving pairs are exactly \(C\times D\). Positivity holds
for every finite refinement of the original states and bonds. In particular
one may type each state by a Levi vertex and give zero weight to forbidden
incidences.

The extraction of two connected regions now applies on this sorted Levi
graph with chamber nodes as its marked part. The distance weights and
component colors are vertex refinements, and the incidence counters are
refinements of the appropriate \(K_i\). The identity record has positive
weight. At termination the matched regions have the same exterior
neighbors, and exchanging them gives a sort-preserving fold exchanging
the selected pair. Since its two marked chambers agree on \(a\), it fixes
the face. The restriction gives a fold on the original vertices. Indeed, any moved
vertices of one chamber are connected through its moved chamber node and
therefore lie on a single open side. A nontrivial orbit cut would give a
partition \(C,D\) that such a fold could not cross.
\end{proof}

\begin{lemma}[Changing sorts]\label{hy:terms}
Suppose \(H\) is connected and weakly norming. Any finite selection of
elements of \(L\) can be used as new sorts by sending each chamber to the
tuple of its blocks and identifying duplicate tuples. The resulting simple
system is weakly norming. The restriction to the chambers of any one block
of a term in \(L\), on their occurring original vertices, is weakly
norming as well.
\end{lemma}
\begin{proof}
Work first with finite laws and nonnegative edge decorations. To append
a meet of two sorts, its new vertex is the occurring pair \((u,v)\).
Give each \(v\) an independent uniform address in \([N]\), and each \(u\)
a table of \(N\) independent values of the required law. At \((u,v)\)
read the entry of \(u\)'s table at \(v\)'s address. With probability
tending to one all addresses are distinct. Conditional on that event,
different pairs read independent entries. Applying decorated H\"older and
passing to the limit justifies the appended sort. A second copy of the
same sort simply uses independent variables at each original vertex.

To append a join, put independent uniform addresses on both sorts and
multiply each decoration by the indicator that its two addresses agree.
The product imposes constancy on each connected component of their
pair-incidence graph. Those components are exactly the join blocks.
Conditional on the constraints, the different blocks have independent
uniform addresses. The same probability multiplies every density in the
H\"older inequality and cancels. A function of an address realizes any
rational finite law by choosing \(N\) divisible by the denominators.
Continuity gives arbitrary finite laws. Iteration appends any desired
list of terms, including equality and universality by connectedness and
simplicity.

Lemma~\ref{hy:marked} gives chamber transitivity. Each automorphism
preserves all the terms, so every projected tuple has the same number
\(d\) of preimages. Pull back the \(d\)th root of each projected decoration.
The product over its \(d\) copies recovers that decoration, in both the
mixed and the monochromatic densities. This proves the projection
assertion. For a term \(T\), project onto the sorts \(P_i\wedge T\).
The result is the vertex-disjoint union of the systems in the individual
\(T\)-blocks. Chamber transitivity makes these systems isomorphic.
Decorating all copies alike and taking roots recovers H\"older on a single
copy. Bounded approximation on finite product partitions extends the
inequalities from finite laws to bounded measurable kernels.
\end{proof}

\subsection{One spectral factor}

We record the splitting used twice below. A tensor product of two systems
on the same sorts takes Cartesian products on each sort and on their
chamber sets. A fold is \emph{atomic} if the moved subgraph in the Levi
graph has two connected components, exchanged by the involution. A fold
decomposes into atoms by acting on one exchanged component pair at a
time. Every factor of a fold fixing a vertex fixes that vertex as well.

\begin{lemma}[Spectral splitting]\label{hy:split}
If \(H\) is connected, has at least two chambers and is chamber-transitive
under folds, there is a sort-preserving isomorphism \(H=Q\otimes F\).
Here \(Q\) is a reflection hypergraph with at least two chambers and \(F\)
is connected. Each atom acts on \(Q\) by the identity or a reflection.
On the slice above any current chamber \(c\) of \(Q\) its residual action
is an automorphism \(h_c\) of \(F\). If the quotient action is the
identity, \(h_c\) is a fold or the identity. If the quotient action is a
reflection fixing a quotient vertex, the atom fixes the whole fibre above
that vertex pointwise.
\end{lemma}
\begin{proof}
Use the normalized Levi Laplacian \(I-D^{-1}A\), self-adjoint in the
degree-weighted inner product. Write \(p(v)\) for evaluation at \(v\) in
an orthonormal basis of the first positive eigenspace, with eigenvalue
\(\lambda\). Distinct chamber rows of the normalized incidence matrix
have different supports, so it has at least two positive singular values.
Its largest singular value is one and is simple by connectedness. Hence
\(0<\lambda<1\). An eigenfunction constant on the chambers, say with
value \(a\), has value \(a/(1-\lambda)\) on all their neighbors.
The chamber equation gives \(a=(1-\lambda)^2a\). Such an eigenfunction
therefore vanishes. In particular the chamber points are not all equal.

For an atom with a given strict side \(B\), an odd eigenfunction vanishes
on the fixed vertices and is determined by its restriction to \(B\).
Minimizing its Rayleigh quotient there is the Dirichlet problem on a
connected subgraph with the original degree weights. The lowest
Dirichlet eigenvalue is simple and its eigenfunction has one strict sign
on \(B\), by Perron--Frobenius. Every odd function is orthogonal to
constants, so an odd first eigenfunction attains that minimum.
Consequently an atom acts as the identity or a reflection on the first
eigenspace. In the latter case the two strict sides are exactly the two
strict half-spaces on the evaluated vertices.

The image of the fold group on these points is a finite real reflection
group. The images of the atoms form a conjugacy-invariant generating set of
reflections. By the Coxeter abelianization, this set meets every
reflection class, so every mirror has an atomic lift
\cite[Lemma~3.3]{R}. Fix a mirror and one of its atomic lifts. If \(p(e)\) lies off
the mirror, each incident vertex point lies in its closed half-space since
an incidence with the other strict half-space would cross the cut.
If \(p(e)\) lies on the mirror, the atom fixes \(e\) and each of
its vertices, since there is one incident vertex per sort. The
\(r+1\) points \(p(e),p(e_1),\ldots,p(e_r)\) consequently lie in a
common closed fundamental chamber. Indeed, their sum has the same
weak sign as every point at every mirror, and is on a mirror only if
all the points are there. A generic small perturbation of the sum
chooses such a fundamental chamber. The point stabilizer of \(p(e)\) is generated
by the mirrors through it, so it fixes all the other points in this list.
By transitivity the chamber point determines its tuple of endpoint points.
The converse follows from
\[
                 r(1-\lambda)p(e)=\sum_i p(e_i).
\]
The resulting simple quotient \(Q\) has the orbit description
\eqref{hy:cosets}, since the stabilizers of the points at a base chamber
are standard parabolics for a common fundamental chamber.

To identify the fibres, orient the simple mirrors toward this fundamental
chamber. Apply a fold whenever some point violates its simple inequality.
The sum of the inner products of all current points with a fixed
interior vector strictly increases, and the configuration ranges over a
finite set. Thus a single word takes each point to the unique dominant
representative of its orbit. Lift this word using the atoms. Each step
on an entire point fibre is either the identity or a bijection induced
by the atom. On two incident base fibres the same choice works on both,
because they are on the same weak side and a fibre on the mirror is
fixed pointwise. Transporting the fibres to their dominant representatives
therefore identifies each incidence block with its base block, in both
directions. This yields \(Q\otimes F\), with \(F\) the system on the base
fibres. Two equal residual chamber tuples would yield equal tuples
upstairs by pairing them with the same quotient chamber, proving
simplicity. Projection of the connected Levi graph onto the Levi graph
of \(F\) is incidence-preserving and onto, proving connectedness. Restricting an atom between two chamber slices induces \(h_c\)
on their residual labels. If it preserves \(Q\) pointwise, the slice
and its endpoint fibres are invariant, so its two sides restrict to a
fold there or an empty move.
\end{proof}

\subsection{Why the coordinate partitions distribute}

\begin{proposition}\label{hy:distributive}
For a connected weakly norming \(H\), the lattice \(L\) is distributive.
\end{proposition}
\begin{proof}
A finite nondistributive lattice contains a five-element diamond \(M_3\)
or pentagon \(N_5\)~\cite{DP}. Choose such a sublattice, with bottom \(d\) and top
\(u\). First project onto the three middle partitions by
Lemma~\ref{hy:terms}. Two chambers coalesce precisely when they belong
to the same \(d\)-block. The components of the projection are exactly
the images of the \(u\)-blocks: joining all three middle partitions
gives \(u\). All components are isomorphic by transitivity on the
original chambers. Since their disjoint union is weakly norming, each
is weakly norming. Work in one component. Joins of the middle partitions
can be computed there because the corresponding chains stay in a single
\(u\)-block. Each strict inclusion remains strict by transitivity on
these blocks. We obtain the same five-element lattice on a connected
three-sort system, now with bottom \(\bot\) and top \(\top\).

On a tensor product, every term in the coordinate partitions is the
product of the terms on the two factors. For a join one can follow the
chain in one factor at a time, holding the other chamber fixed.
In a reflection system the coordinate partitions are coset relations
for the standard parabolics. Their meets and joins correspond to
intersections and unions of the generator sets, so their lattice is
distributive. Split the three-sort system as \(Q\otimes F\) by
Lemma~\ref{hy:split}. In a diamond the three middle elements \(A,B,C\)
have pairwise meet \(\bot\) and pairwise join \(\top\). In \(Q\),
\[
 A_Q=A_Q\wedge(B_Q\vee C_Q)
    =(A_Q\wedge B_Q)\vee(A_Q\wedge C_Q)=\bot .
\]
The other two projections are also \(\bot\), contradicting
\(|E(Q)|>1\).

For a pentagon, write \(A<B\), \(A\wedge C=B\wedge C=\bot\) and
\(A\vee C=B\vee C=\top\). Distributivity in \(Q\) gives
\(B_Q=B_Q\wedge(A_Q\vee C_Q)=A_Q\). Hence \(A_F<B_F\) still holds,
and both meet and join identities hold on \(F\).

We claim the residual pentagon inherits the two local transitivity
statements at \(A\)-vertices and \(C\)-vertices. For this, consider
an automorphism \(h\) of \(F\) fixing one of those sorts pointwise.
If it fixes the \(A\)-sort, it fixes the \(B\)-sort as well. When it
moves a chamber \(e\), the \(C\)-blocks of \(e,he\) are distinct
because \(B\wedge C=\bot\). Exchange these two \(C\)-blocks by acting
as \(h\) on the first and \(h^{-1}\) on the second, fixing all other
vertices. This gives a fold taking \(e\) to \(he\). If \(h\) fixes the
\(C\)-sort, use the same construction on the \(B\)-blocks of \(e,he\),
moving their \(A\)-vertices with them. This works because every
\(A\)-block lies inside one \(B\)-block.

Now fix a residual vertex \(x\) of either indicated sort and a quotient
vertex \(a\) of that sort. Given residual chambers \(e,f\) through \(x\),
choose a quotient chamber \(c\) through \(a\). A word of involutions
fixing \((a,x)\) carries \((c,e)\) to \((c,f)\) by
Lemma~\ref{hy:marked}. Split each involution into atoms and follow the
residual chamber along the word. An atom acting trivially on \(Q\)
restricts to a fold or the identity fixing \(x\). For a visible reflection
the entire fibre over \(a\) is fixed. Its residual automorphism therefore
fixes the marked sort pointwise. The block exchanges just constructed
realize its action on the current chamber by a fold fixing \(x\).
This proves the two local transitivity statements downstairs. As
\(A_F\vee C_F=\top\), they imply chamber transitivity there. We have
obtained a smaller pentagon with the same two local transitivity
properties. The argument can be iterated using only these properties,
which is impossible by strict decrease of the chamber count.
\end{proof}

\begin{figure}[htbp]\centering
\begin{minipage}[c]{.32\linewidth}\centering
\begin{tabular}{ccc}
\(x_1\)&\(x_2\)&\(x_3\)\\ \hline
0&0&0\\0&1&1\\1&0&1\\1&1&0
\end{tabular}
\end{minipage}\hspace{.04\linewidth}
\begin{minipage}[c]{.39\linewidth}\centering
\begin{tikzpicture}[x=1.05cm,y=.69cm,every node/.style={font=\small}]
\coordinate (lo) at (0,0); \coordinate (hi) at (0,2);
\foreach \x/\i in {-1/1,0/2,1/3}{
  \coordinate (m\i) at (\x,1);
  \draw (lo)--(m\i)--(hi);
  \fill (m\i) circle(1.5pt);}
\fill (lo) circle(1.5pt) (hi) circle(1.5pt);
\node[below] at (lo) {\(\bot\)}; \node[above] at (hi) {\(\top\)};
\node[left] at (m1) {\(P_1\)};
\node[above right,inner sep=1pt] at (m2) {\(P_2\)};
\node[right] at (m3) {\(P_3\)};
\end{tikzpicture}
\end{minipage}
\caption{The four even-parity triples. Two coordinates determine the
third, so any two coordinate partitions meet in equality. Any two join
to the universal relation, giving the diamond. Proposition~\ref{hy:distributive}
excludes this system. Including the four odd triples gives the complete
cube, a reflection hypergraph for the three commuting coordinate flips.}
\label{hy:parity-figure}
\end{figure}

\subsection{Recovering all the sorts}

Consider the connected weakly norming system with one sort for every
\(j\in L\), whose vertices are the blocks of \(j\). Adjoining these sorts
is legitimate by Lemma~\ref{hy:terms}. The \(\bot\)-sort has one private
vertex per chamber, so it preserves all original chambers. The
\(\top\)-sort connects them all. Each vertex star is transitive under
folds fixing that vertex by Lemma~\ref{hy:marked}. We show that all these
local transitivity statements survive a spectral splitting. This time
there may be arbitrarily many sorts.

Apply Lemma~\ref{hy:split}. In the residual factor let \(R_j\) denote
the partition of sort \(j\), indexed by the \emph{original} lattice
\(L\). The map \(j\mapsto R_j\) preserves lattice operations and both
bounds because terms evaluate coordinatewise on products. For \(j\in L\)
define
\[
   M_j=\bigvee_{k:\,j\not\leq k}R_k,\qquad
   D_j=\bigvee_{k<j}R_k .
\]
Empty joins mean \(\bot\). Distributivity gives
\begin{equation}\label{hy:panel-id}
                     R_j\wedge M_j=D_j.
\end{equation}
Indeed, if \(j\not\le k\) then \(j\wedge k<j\). Conversely each
\(k<j\) occurs in \(M_j\) and is below \(j\).

Prove local transitivity for the sorts \(j\) in an order extending the
lattice order. Suppose it holds for every \(k<j\). Let \(h\) be a
residual automorphism fixing all \(j\)-vertices, and \(e\) a chamber
through a given \(j\)-vertex \(x\). We first show that \(e\) and \(he\)
are in the same orbit under folds fixing \(x\). Every vertex of a sort
\(k\geq j\) is fixed because its block is a union of \(j\)-blocks.
Every vertex of each other sort belongs to a single \(M_j\)-block.
Write \(B\) for the \(M_j\)-block of \(e\). If \(hB\ne B\), interchange
the vertices supported in \(B\) and \(hB\) by \(h\) and \(h^{-1}\),
fixing the sorts \(k\ge j\) and everything elsewhere. This is a fold because
the moved vertices of any chamber all belong to the same one of the two
blocks. The private sort distinguishes the two chambers if a move occurs
(the case \(j=\bot\) already fixes every chamber). If \(hB=B\),
then \(e\) and \(he\) share \(x\) and \(B\), so they lie in one
\(D_j\)-block by \eqref{hy:panel-id}. A chain joining them has steps
that share a \(k\)-vertex with \(k<j\). Each such step is realized by
folds fixing that \(k\)-vertex by induction. These folds fix the
containing \(j\)-vertex \(x\) as well.

For any \(e,f\) through \(x\), take a marked word upstairs from
\((c,e)\) to \((c,f)\) fixing \((a,x)\), with \(c\) incident to the
quotient \(j\)-vertex \(a\). As in the pentagon proof, each atom either
induces a residual fold fixing \(x\), or acts on the current residual
chamber by an automorphism fixing all \(j\)-vertices. The preceding
paragraph keeps both kinds of steps inside the orbit under folds fixing
\(x\). This proves local transitivity on sort \(j\).

The residual is connected and has strictly fewer chambers. It retains
the same lattice identities and marked transitivity at every sort.
Continue until only one chamber remains, which has the trivial group
presentation. Taking the direct product of the extracted Coxeter systems
gives a reflection presentation for the enlarged system. Forget all
sorts except the original \(P_i\). Its orbit formula \eqref{hy:cosets}
gives precisely the original chamber tuples. This proves the implication
from weak norming to a reflection presentation for connected systems.

\paragraph{From a presentation to a norm.}
In \eqref{hy:cosets} orient each simple reflection toward the fundamental
chamber. The finite-orbit folding argument in Lemma~\ref{hy:split}
moves every chamber to its dominant representative in one common word
\cite[Section~5]{CL}. Conversely suppose we have a collapsing word and
choose a finite list of nonnegative kernels, each normalized to have
monochromatic density one. Among the assignments of these kernels to
chambers, pick one maximizing the mixed density. Conditioning on the
fixed vertices of a fold and applying Cauchy--Schwarz bounds this
density by the geometric mean of the two densities obtained by copying
one side across the other. Both new assignments must still maximize it.
Copy according to the collapsing word in reverse composition order.
The final assignment is constant, so the original maximum is one.
Rescaling gives weak H\"older, with zero cases obtained by adding a
positive constant and passing to the limit. Expanding a sum of kernels
now gives the triangle inequality. Placing \(|W|\) at one chamber and
\(1\) elsewhere gives \(\mathbb E|W|\le\|W\|_{r(H)}\), proving
definiteness. This also explains why these assertions concern a norm on
the whole product space.

\paragraph{Disconnected systems.}
For ordinary graphs tested on symmetric kernels, Garbe, Hladk\'{y} and Lee proved that all edge-containing components of a weakly norming graph are isomorphic~\cite[Theorem~1.2]{GHL}. Here the isomorphisms must preserve every named part. The following argument covers every positive rank. For distinct
connected components \(H_i,H_j\), write \(m_i=|E(H_i)|\), \(m=|E|\).
Applying decorated H\"older with a positive kernel \(U\) on \(H_i\)
and \(1\) elsewhere gives \(t_{H_i}(U)\le t_H(U)^{m_i/m}\).
The product of these inequalities is an equality, so
\(t_{H_i}(U)^{m_j}=t_{H_j}(U)^{m_i}\). The identity also holds for
nonnegative \(U\) by continuity. Consequently the disjoint unions of
\(m_j\) copies of \(H_i\) and \(m_i\) copies of \(H_j\) have identical
densities and the same number of chambers. They have the same size in
each sort, by testing the indicator of a set of measure \(p\in(0,1)\)
in that coordinate. Taking the indicator kernel of a finite target
now gives equality of their homomorphism counts into every finite
partite target. Inclusion--exclusion over target vertices gives equality
also for maps surjective in every sort. Taking the first union as
target and using its identity map gives a bijection on vertices from
the second union. The chamber counts give a bijection on chambers,
proving isomorphism. In particular \(H_i\cong H_j\).

On \(k\) disjoint copies the density is the \(k\)th power of the
component density, so the weak norming property is exactly that of
one component. To extend a reflection presentation of the component to the union,
take its product with the action of the symmetric group on \(k\)
names, attaching the same name in every sort. The stabilizer of one
name is a standard parabolic for adjacent transpositions. This gives
the implication to \eqref{hy:cosets} without a connectedness assumption.
The other two implications above apply directly to disconnected systems.
This completes the proof of Theorem~\ref{thm:higher}. In rank one every component is a single vertex
and its singleton chamber. On \(k\) vertices the weak density is
\((\mathbb E|W|)^k\), giving the \(L^1\) norm.

\paragraph{Formal statement.}
The Lean declaration \texttt{HypergraphModel.characterization} also
includes the finite and interval tests and decorated H\"older. Its chamber
model permits repeated tuples. In that model the chamber set has its
own coset description \(W_0/W_K\), with \(K\subseteq\bigcap_i I_i\).
The vertex sorts record only the cosets in \eqref{hy:cosets}. For simple
systems, as in Theorem~\ref{thm:higher}, the tuple determines the chamber
and \(K=\bigcap_i I_i\).

\appendix

\section{The reflection selection in the signed theorem}\label{sec:signed-app}

We prove Lemma~\ref{sg:selection}. Its hypothesis supplies more information than a transitive group of stable involutions. The individual moves reverse the signs of moved edges, and moves fixing a vertex suffice to connect all its incident edges. Both properties survive projection to the twin-free graph, and both enter the type analysis.

\subsection{Marking two incident edges}

Fix the signing $\alpha$ of $H$ used in the proof of Theorem~\ref{sg:criterion}. For a fold involution its \emph{contacts} are the fixed vertices adjacent to a moved vertex. Call an atom \emph{admissible} if its contacts are independent and it reverses $\alpha$ on every edge it moves. Fixed edges may remain anywhere outside its contacts.

\begin{lemma}\label{sg:marks}
The admissible atoms act transitively on edges. For every vertex $v$, the admissible atoms fixing $v$ generate a transitive group on the edges incident with $v$.
\end{lemma}
\begin{proof}
Here are the additional marks and weights needed in the atomic crossing argument. Replace each edge by a vertex of a third sort adjacent to its two endpoints. A finite weighted target on this incidence graph gives a kernel
\[
             W_s(x,y)=\sum_z b(z) B_0(x,z) B_1(y,z)e^{s g(z)}
\]
with an edge state $z$, complex weights $b,B_0,B_1$ and a real observable $g$. The two vertex activities are nonnegative. To partition the original edges use $W_s$ on the first class and $W_t$ on the second. On a negative edge all three complex weights are conjugated. If $p$ is the edge fraction in the first class and $Z(s,t)$ the decorated integral, then
\[
     \operatorname{Re} Z(s,t)\le |Z(s,t)|
          \le Z(s,s)^p Z(t,t)^{1-p}
          \le pZ(s,s)+(1-p)Z(t,t).
\]
The diagonal integrals are nonnegative by complex norming for a connected graph with a three-edge path~\cite[Theorem~4.12]{LS}. Equality holds at $s=t$. The mixed derivative gives the same positive family, now with the two marks on edges.

For the local statement let the first class be a nonempty proper subset of the star at $v$, and take the second class to be its complement in the whole edge set. Choose target marks on opposite sides in that star. Give each vertex variable in the part of $v$ an independent fair sign, copy this sign onto each adjacent edge state, and multiply the observable at each mark by that sign. Averaging kills pairs with distinct endpoints in this part. In each surviving pair the first mark lies at $v$, so the other mark also lies there.

Use the distance, component and boundary selections of the unsigned proof on the three-sorted incidence graph. Their auxiliary unmarked weights are nonnegative and the coefficients on the two observables are real. They preserve the real-part inequality for arbitrary original complex weights. The terminal identity record remains. In a terminal diagonal record the two regions project isomorphically onto a common target region, each type in this region has exactly two preimages, and its outside neighbors each have a unique preimage.

One more averaging forces the colour constraint. For a projected record $f$ put $d_f(q)=\sum_{e:f(e)=q}\alpha(e)$ for each edge type $q$. Multiply each edge-state activity of type $q$ by $e^{i\theta_q}$. With independent uniform angles $\theta_q,\phi$, multiply the observables at the two target marks by $\sqrt2\cos\phi$ and $\sqrt2\cos(\phi+\sum_q\alpha(q)\theta_q)$. The joint factor after averaging is
\[
   \begin{cases}
     \mathbf 1_{d_f=0}, &\text{both source marks have the same image},\\
     (\mathbf 1_{d_f=\alpha}+\mathbf 1_{d_f=-\alpha})/2,
                        &\text{the images differ}.
   \end{cases}
\]
Indeed, averaging over $\phi$ gives $1$ or $\cos(\sum_q\alpha(q)\theta_q)$, and the remaining integral extracts a Fourier coefficient. The identity still contributes positive weight to the mixed coefficient. Evaluating the positive quadratic form at the unit target gives a surviving diagonal record.

Exchange the two regions using this record. At every moved edge type the two preimage signs add to zero. Each fixed vertex adjacent to a moved vertex touches a moved edge-state, so its type is a terminal boundary type with a unique preimage. An edge between two such fixed vertices would be alone above its edge type, contradicting $d_f=0$. The resulting fold therefore has independent contacts. Each moved edge-state has a moved endpoint. Paths through such states between moved vertices correspond exactly to original edges between moved vertices, so the fold descends to an atomic fold of $H$. For a shared pair of marks the fold preserves their common endpoint. Crossing every nontrivial cut on the whole edge set or on the chosen star proves the two assertions. The complete weighted-record construction is in \suppref{signed-extraction}{Fourier selection in the marked-fold extraction for signed graph norms}.
\end{proof}

\subsection{Three orbits of a reflection group}

An atom of $H$ inducing a nonidentity permutation of twin classes projects to an atom of $G$, and fixes every copy over a fixed class. Indeed, two moved copies exchanged within a single fixed fibre have identical neighbors. Any moved neighbor would connect the two opposite open halves. Those copies are therefore isolated in the moved graph, which by atomicity makes their transposition the whole involution. In the remaining case every moved type has a moved neighbor, since otherwise it would be a twin of its image in $G$. Complete incidence puts all copies of a moved type in one component, so the quotient has precisely two exchanged moved components. Hence independent contacts descend through the complete incidences. Let $T$ consist of the nonidentity projections of the admissible atoms of Lemma~\ref{sg:marks}. Their group is edge-transitive on $G$.

By~\cite[Theorem~B.3]{R} the intrinsic finite reflection group $W$ of $G$ has all its atoms as reflections. Choose a fundamental chamber so that the base left and right vertices have stabilizers $W_I,W_J$. Write $S$ for the simple generators and $K=I\cap J$, so the edges have stabilizer $W_K$. Connectivity of the graph implies $I\cup J=S$. Consider the irreducible components $W_i$ of $W$. The left parts, right parts and edge sets are products of the corresponding coset spaces of the $W_i$. Projection of paths gives connectedness of $G_i$, and twins there would give twins upstairs with all other coordinates fixed. A nontrivial effective factor thus has two nonsingleton parts, and in it both $I$ and $J$ are proper. A rank-one component cannot occur.

Every graph automorphism permutes the irreducible factors because their reflection sets are exactly the components of the graph on atoms in which noncommuting atoms are joined. Indeed, the simple reflections in an irreducible component are connected there, and conjugating a reflection $a$ by a simple $s$ either leaves it fixed or connects both $a$ and $sas$ to $s$. Every reflection arises by such conjugations. The coordinate of a point in the $i$th factor is equivalently its orbit under the other factors, so automorphisms permute these coordinates by coordinate bijections.

Fix a factor and suppress the subscript $i$. Write $T_i$ for the members of $T$ in that factor. The following data descend to it.
\begin{enumerate}
\item $T_i$ generates an edge-transitive group. Its members fixing any vertex $u$ generate a group transitive on $N(u)$. These follow by projecting Lemma~\ref{sg:marks}, with a chosen clone of the full vertex tuple over $u$ for the second assertion. All other factor reflections act trivially on the chosen coordinate.
\item For $U\in\{I,J,K\}$ the count
\begin{equation}
              |T_i\cap wW_Uw^{-1}| \quad (w\in W_i)
              \label{sg:fixed-count}
\end{equation}
is constant. To see this, the global symmetries preserving or reversing $\alpha$ are transitive on each full product and preserve $T$. The stabilizer of factor $i$ is transitive on each of its three coordinate sets. Otherwise a proper nonempty orbit there transports consistently to such a subset at each conjugate factor, and the number of coordinates lying in the transported subsets is an invariant of the full product that takes at least two values. Now conjugate the point stabilizers to obtain \eqref{sg:fixed-count}. The same count holds within a root class preserved by the factor stabilizer.
\item Fix one edge in each of the other factors and retain both copy labels. The induced graph on this slice is $G_i(p,q)$. Its signing comes from the single restriction of $\alpha$. A lift of any member of $T_i$ preserves this slice, fixes all copies over fixed types and reverses all its moved edges.
\end{enumerate}
These statements also cover automorphisms interchanging isomorphic factors. See \suppref{signed-factor-reduction}{Reduction of signed graph norms to irreducible reflection factors}.

For a reflection fixing an edge, at least one of its two endpoints is active. Translate the edge to the base edge. The reflection's root belongs to an irreducible component of $K$. In an effective presentation this component attaches to a node outside $K$, in $I$ or in $J$. If it attaches in $I$, the orbit of the root under its larger irreducible component in $I$ spans that component's reflection space. Some conjugate therefore lies outside $W_K$, hence outside $W_J$. The neighbors of the left vertex are the cosets $uW_J$, $u\in W_I$, so one of them moves. The argument in $J$ gives activity on the right. In particular if a component of $K$ attaches to both exclusive sides, each of its simple reflections fixes a contact edge, an edge whose two endpoints are active. Its entire conjugacy class is disqualified from $T_i$.

\begin{lemma}\label{sg:classes}
If $T_i$ is conjugation-invariant in $\langle T_i\rangle$, each of its members is eligible. If both multiplicities are even, each member is eligible without the conjugation hypothesis.
\end{lemma}
\begin{proof}
A fixed edge of a member of $T_i$ has at least one active endpoint by the preceding argument, and it has at most one by independence of contacts. Thus if both multiplicities are even we can select all passive fixed types for Lemma~\ref{sg:wall}.

Suppose now that the right multiplicity is one. For a fixed left type $u$, colour $N(u)$ by the signs of the actual edges from a chosen clone of $u$ on the slice. Join $v$ to $tv$ whenever $t\in T_i$ fixes $u$ and $tv\ne v$. The move graph is connected by the local transitivity above, and the row of signs gives a bipartition. Conjugation-invariance implies that each $t$ fixing $u$ is an automorphism of this graph. If it moves any neighbor, it exchanges the two colours somewhere, so uniqueness of the bipartition makes it exchange them everywhere. Consequently the left endpoint of each fixed edge is passive. When the left multiplicity is even, choosing the passive fixed left types gives the required lift. When both multiplicities are one, the symmetric argument makes the right endpoint passive as well. This excludes all fixed edges, since at least one endpoint must be active.
\end{proof}

Thus when both sides have even multiplicity the extraction already supplies an edge-transitive group of eligible reflections in every factor. The finite-type argument is needed when at least one part has singleton fibres.

\subsection{The irreducible factors}

We record the finite-type argument, including the exceptions to conjugacy invariance. A reflection subgroup generated by eligible atoms and transitive on edges suffices. If $K$ is empty, every reflection is already eligible, since a fixed edge would have nontrivial stabilizer. This deals with all dihedral factors, where two nonempty exclusive subsets exhaust the diagram. In the remaining paragraphs assume $K\ne\varnothing$. Write $T$ for the selected set $T_i$ in the single factor.

\paragraph{Type $A$.}
View the edges as ordered partitions of the ground names of the symmetric group. There are at least three blocks, and some block has size at least two. Let $a_{ij}$ indicate the presence of the transposition $ij$ in $T$. Its number of edges within the blocks is constant by \eqref{sg:fixed-count}. Place $x,z$ in a repeated block and $y,w$ in two different outside blocks. Compare exchanging $x,y$ before and after exchanging $z,w$. Terms depending on fewer than both swaps cancel, leaving
\begin{equation}
                  a_{xz}-a_{yz}=a_{xw}-a_{yw}.
                  \label{sg:four-names}
\end{equation}
Relative to a reference name $o$, the difference $a_{ij}-a_{oj}$ is independent of $j\notin\{i,o\}$. Symmetry then gives $a_{ij}=u_i+u_j+c$ for $i\ne j$. The $u_i$ have at most two values differing by one. If each value occurred at least twice, two entries of $a$ would differ by two. Thus the graph of transpositions is complete, empty, a star, or the complement of a star. Edge-transitivity requires a connected graph on names because these transpositions preserve the number of names from each component in each block. A star is also impossible. Take a left vertex with an $I$-block split into at least two $K$-blocks that avoids the center. This is possible since $I\supsetneq K$ and $I$ has at least two blocks. Star transpositions fixing the left vertex act only in the block containing the center, so they cannot be transitive on the refinements of the chosen block. Thus $T$ is the entire reflection class, and Lemma~\ref{sg:classes} applies.

\paragraph{Types $B$ and $D$.}
For $B_n$ ($n\ge3$) and $D_n$ ($n\ge5$), use signed permutations of $n$ coordinates. Long root lines are $e_i-e_j,e_i+e_j$. Type $B$ also has the short lines $e_i$. Represent each coset orbit by the orbit of a vector in the closed fundamental chamber. The blocks of its coordinate names consist of equal positive magnitudes and a possible zero block. At least one of the two proper endpoint parabolics has a repeated positive magnitude. Indeed, if all positive magnitudes were distinct at both endpoints, each stabilizer would be generated by an end block of zero coordinates. In $B_n$ the resulting sets of generators are terminal tails. In $D_n$ a zero block of size zero or one contributes no generator, while a block of size at least two contains both fork generators and the intervening terminal chain. Thus the zero-block parabolics are nested even at the fork, and their union cannot cover the simple diagram.

The ordinary and negative swaps on a fixed pair occur together in $T$, or both are absent. Indeed, on an endpoint orbit with a repeated positive magnitude, vary the signs of its coordinates in \eqref{sg:fixed-count}. The coefficient of the character $\varepsilon_i\varepsilon_j$ is half the difference of the indicators of the two swaps whenever that pair carries the repeated magnitude (up to the sign convention for the base vector). These characters are distinct and nonconstant even on the even-sign group when $n\ge5$. Type $B$ permits arbitrary signs, and its two root classes have distinct cardinalities, so its long-root count may be used separately. Relabelling the repeated pair proves the assertion. Let $P$ be the graph of the pairs carrying both swaps. At least two magnitudes occur in the flag orbit: equal positive magnitudes in all slots give a maximal parabolic stabilizer, whereas $K$ omits at least two simple generators. The all-zero vector has stabilizer $W$. Thus $P$ is connected because sign changes preserve magnitudes and swaps in distinct components could not permute the positions of distinct magnitudes transitively on the flag orbit. Writing $Z$ for a zero block and $B$ for a positive block, the fixed long-root count is now
\[
                         2e_P(Z)+\sum_{B}e_P(B).
\]

For a repeated block and at least three blocks, the double swap giving \eqref{sg:four-names} acquires as factor the positive weight of that block. With two blocks of size at least two, put $x,z$ in one and $y,w$ in the other to obtain the sum of their weights as the factor. Thus $P$ is complete or a star in either case. With all blocks singletons, the edge stabilizer is trivial except possibly for one short reflection in type $B$. In that case let $N$ be the kernel of the product of the coordinate signs, generated by the long reflections. The only nonidentity member of $W_K$ changes the sign of the zero slot. Hence $W=NW_K$ and $N\cap W_K=1$, so $N$ acts regularly on $W/W_K$. This also treats $B_3$, where $N$ has order $24$ and the edge orbit has $24$ elements. All its long reflections have empty fixed edge set.

Here are the remaining checks for a star and for the two-block pattern $(n-1,1)$. In type $B$, the short reflections correspond to coordinate slots. The two ends of a long-root pair are exactly the short reflections that fail to commute with it. The global signed symmetries for the factor consequently permute the slots and preserve $P$. At the endpoint containing the short simple generator, the zero block has a fixed size between one and $n-1$. The short reflections fixing an endpoint coset are precisely the slots of its zero block, so these blocks are carried to one another by the projected symmetries. The intersection of a zero block with any slot orbit has constant size by transitivity. Replacing one member of the zero block by another shows that there is just one slot orbit. This excludes a star and makes the selected short roots all or none.

In type $D$, if $P$ is a star then on each of the three coset orbits the weighted internal count is the weighted degree of its center. Thus that degree is independent of the position of the center. Equivalently the weighted graph of pairs of parabolic root lines has constant degree for $I,J$ and $K$. The two larger parabolics each contain a simple root outside $K$ and hence have strictly larger total degree than $K$. If the first omitted ordinary chain link of $K$ is $j\le n-2$, at least one of $I,J$ omits that link as well. The component of the first name consists of precisely $1,\ldots,j$ in both parabolics, with degree $j-1$ there, a contradiction. If no such link is omitted, both fork tips are absent from $K$. Its block on $1,\ldots,n-1$ has degree $n-2$ and its last name has degree zero. This also excludes a star.

For the residual $(n-1,1)$ pattern a large zero block would give a maximal parabolic, impossible with two distinct omitted nodes. With a repeated positive block the shared diagram is a path of type $A_{n-2}$, apart from maximal stabilizers already excluded. For $D_n$ use coordinates $x_1\ge\cdots\ge x_{n-1}\ge |x_n|$ and, if necessary, exchange the two fork labels by changing the sign of $x_n$. When the repeated block occupies the first $n-1$ slots, the missing nodes are the two fork tips. When it occupies the last $n-1$, the missing nodes are the first chain node and one fork tip. In either case both attach to the connected shared path. In $B_n$ the same conclusion holds when the singleton is first. A shared long reflection would then have an edge with two active endpoints. All long reflections would be absent from $T$, contradicting connectivity of $P$.

The remaining $B_n$ incidence is between the vertices and the edges of the $n$-cube. Suppose the cube-edge fibres have size one. At any clone of any cube vertex $u$, the signs on its $n$ incident directions give a bipartition of $P$. Indeed, on a pair $ij\in P$, one signed swap fixes $u$, fixes its clone and exchanges those directions. The bipartition is unique up to reversal. Apply the same reflection at a cube vertex that it moves. Its lift takes a clone row at that vertex to the negative of a clone row at its image. Its permutation on directions interchanges the opposite signs at $i,j$ and fixes the other directions, at least one of which exists. This cannot preserve the bipartition even up to reversal. Hence the cube-edge multiplicity is even. Every geometric reflection then has a stable lift. Select the fixed cube edges whose two endpoint vertices are fixed, and pair their copies. A fixed cube edge has precisely two endpoints and these are either both fixed or exchanged. This is exactly the wall test. These checks give either an edge-transitive eligible group directly or a closed selected set to which Lemma~\ref{sg:classes} applies. Coordinate and endpoint details are in \suppref{classical-twin-lifts}{Stable folds in signed twin blow-ups of Weyl bigraphs} and \suppref{signed-type-d-census}{Three parabolic reflection counts in type $D$}.

In $D_4$ a nonempty $K$ has at most two nodes. A single node determines every reflection indicator by \eqref{sg:fixed-count}, since all roots are conjugate. Two adjacent nodes leave a shared component attaching to both outside leaves, which is excluded by contact. Two nonadjacent nodes are leaves, and one shore adds the third commuting leaf. The difference between its reflection set and that of $K$ is exactly this third reflection. The difference of the two constant counts again determines every indicator.

\paragraph{Exceptional types.}
For $U=I,J,K$ and a uniformly random $w\in W$, let $X_U(w)$ be the indicator vector of the reflections in $wW_Uw^{-1}$, with the root lines indexing its entries. Equation~\eqref{sg:fixed-count} means that $\langle X_U,\mathbf1_T\rangle$ is constant. The common kernel of the three covariance matrices therefore contains $\mathbf1_T$. Its dimension is at least the number of reflection classes. Equality implies that $T$ is a union of classes. These ranks can be checked without enumerating $W$. On the orbit $O_{ab}$ of an ordered pair of lines the second moment is
\[
       \mathbb E[X_U(a)X_U(b)]
        =\frac{|O_{ab}\cap(\mathcal T_U\times\mathcal T_U)|}{|O_{ab}|},
       \qquad \mathcal T_U=\{t:t\text{ is a reflection of }W_U\}.
\]
Starting with simple roots, close their lines and their ordered pairs under the simple-generator permutations. Membership in $\mathcal T_U$ means that the support of a root in the simple basis lies in $U$. The companion programs use integer coordinates in type $E$ and, for the noncrystallographic types, pairs of integers for elements of $\mathbb Z[(1+\sqrt5)/2]$. The table gives the number of root lines and lists the masks left by each test.
\[
\begin{array}{c|r|l|l}
\text{type}&\text{lines}&\text{test}&\text{exceptions}\\\hline
E_6&36&\text{rank of the edge incidence matrix}&\text{one central }D_4\\
E_7&63&\text{rank of the edge incidence matrix}&\text{none}\\
E_8&120&\text{rank of the edge incidence matrix}&\text{none}\\
H_3&15&\text{three covariance matrices}&\text{none}\\
H_4&60&\text{three covariance matrices}&\text{none}\\
F_4&24&\text{three covariance matrices}&\text{six masks up to shore exchange}
\end{array}
\]
In the $E$ types, full column rank of the edge incidence matrix suffices because every row has the same positive sum. The sole $E_6$ defect has both exclusive nodes attached to the central $D_4$. This forces a contact edge for a simple reflection of $K$, excluding the unique reflection class. For $H$ and $F$, the test stacks the three covariances and reduces modulo $1000003$. The denominators are units modulo this prime, so attaining the complementary rank there suffices over the rationals. The two exact calculations, including enumeration of all masks, are in \suppref{classical-exceptional-types}{Local colour reversal on parabolic orbits of classical and exceptional Weyl groups} and \suppref{exceptional-walls}{Stable folds for the $F_4$, $H_3$ and $H_4$ graph norms}.

Label the $F_4$ path $0,1,2,3$ along its bonds $3,4,3$. Up to reversal and shore exchange the six exceptions are
\[
\begin{array}{c|c|c}
 K&I\setminus K&J\setminus K\\\hline
 01&2&3\\
 0&1&23\\
 1&0&23
\end{array}
\]
The two root classes contain the simple pairs $0,1$ and $2,3$. Killing the latter pair gives a retraction onto $W_{\{0,1\}}\cong S_3$ because the middle bond is even. Its kernel is generated by the conjugates of the deleted simples. In the first row this kernel is edge-transitive and its reflections all act freely on edges. In each singleton row there are $576$ edges. A singleton edge stabilizer and \eqref{sg:fixed-count} show that its entire root class is either selected or omitted. The other class alone generates a subgroup of order $1152/6=192$, too small to be transitive, so the singleton class is selected. In the second row a reflection of that class fixing an edge is active at the left endpoint and passive at the right. If $q$ is even, pair the passive right fibres, giving all geometric reflections a stable lift. If $q=1$, the three neighbors at a left vertex furnish the natural three-point action of $W_{\{0,1\}}$. All three transpositions fix each clone and reverse the two edge signs they exchange. This would require three pairwise opposite signs. In the last row the common node touches both exclusive sides, producing a forbidden contact edge. This finishes the finite-type analysis.

\begin{proof}[Conclusion of Lemma~\ref{sg:selection}]
In each effective factor we have found a group generated by eligible reflections and transitive on its edges. Each such reflection is an atom on the whole graph by the intrinsic presentation. Its passive wall choice lifts to the whole graph by choosing a fixed vertex tuple exactly when its coordinate is chosen there. Incidence projects to incidence, so both conditions of Lemma~\ref{sg:wall} still hold with the original $p,q$. Acting one factor at a time makes the generated group transitive on the product of the edge sets, as required.
\end{proof}

\section{Formal statements and reproducible checks}\label{sec:verify}

The supplement contains two Lean~4.30.0 projects with pinned dependencies. The first, \texttt{BigraphNorms}, proves the seven-way equivalence directly from the analytic predicates and the definition of a fold. In particular, the predicates for weak norming and decorated H\"older quantify over arbitrary probability spaces. The second, \texttt{SignedGraphNorms}, contains the higher-rank theorem, the connected unsigned recognition criterion, and the formal results for real norms. The following list uses declaration names within the indicated namespaces.

\begin{description}[leftmargin=1.35em,style=nextline]
\item[Theorem~\ref{thm:weak}.] In \texttt{Bigraph\allowbreak{}Norms.\allowbreak{}Bigraph}, the declaration \texttt{seven\_conditions} asserts equivalence of the seven predicates. The analytic input of Proposition~\ref{prop:cross} and its atomic conclusion are the statement of \texttt{Weakly\allowbreak{}Norming.\allowbreak{}atomic\allowbreak{}Crossing}.
\item[Theorem~\ref{thm:signed}.] In namespace \texttt{StableCutPercolating}, \texttt{signedHolder} gives the signed H\"older inequality and \texttt{norm} gives definiteness under the path hypothesis. The formal converse covers nontrivial twin fibres on both shores. It also covers arbitrary multiplicities for products of dihedral factors and factors of types $A,D,E,H$ with the factor data specified in \nolinkurl{FiniteFactorCharacterization.lean}. For $A_n$ and $D_n$ ($n\ge5$ in the $D$ case), it takes as input the standard permutation realization with its simple generators. For $D_4,E_6,E_7,E_8,H_3,H_4$ the specified Coxeter matrix suffices. For rank two it suffices to give the rank. In namespace \texttt{NamedFiniteFactors}, \texttt{signed\_\allowbreak{}seminorm\_\allowbreak{}tfae} and \texttt{signed\_norm\_tfae} record the combined conclusions. The general $B_n$ ($n\ge3$) and $F_4$ necessity steps are the mathematical arguments in Appendix~\ref{sec:signed-app}. These two necessity cases remain to be formalized.
\item[Theorem~\ref{thm:counter}.] The namespace \texttt{OddCycleBlowup} contains both parts of the counterexample. The declaration \texttt{stable\allowbreak{}Edge\allowbreak{}Group\_\allowbreak{}transitive} proves edge transitivity. The declaration \texttt{fails\_\allowbreak{}symmetric\_\allowbreak{}triangle} proves failure of the real triangle inequality on symmetric kernels. The independent rational calculation in \nolinkurl{check_midpoint.py} checks both the rectangular matrices and the five-state symmetric realization with $a=100/101$.
\item[Theorem~\ref{thm:algorithm}.] \texttt{Recognition.\allowbreak{}input\allowbreak{}Accepted\_\allowbreak{}iff} proves the connected unsigned decision criterion with twin classes included. It uses exact real eigenspaces. Section~\ref{sec:algorithm} supplies the polynomial bit bound and the signed decision rule. The exact reference implementation is \nolinkurl{recognize_graph_norms.py}. The independent comparison with exhaustive fold search is \nolinkurl{verify_spectral_recognition.py}.
\item[Theorem~\ref{thm:higher}.] \texttt{Hypergraph\allowbreak{}Model.\allowbreak{}characterization} identifies the finite and measurable analytic conditions, the Coxeter presentation, and percolation. Its chamber model contains the simple $r$-partite systems of the theorem for every $r\ge1$.
\end{description}

From each project directory, \texttt{lake build} builds the library and \texttt{lake env lean Verify.lean} prints theorem statements or their transitive axiom dependencies. The audited main declarations use propositional extensionality, classical choice and quotient soundness. The source archive includes the audit output. In particular the proof of Theorem~\ref{thm:weak} does not depend on a finite enumeration of graphs.

\paragraph{Supporting calculations.}
The following six notes in the supplement give expanded arguments for the signed reflection selection. Each is supplied in PDF and TeX. The scripts \nolinkurl{verify_exceptional_root_ranks.py} and \nolinkurl{verify_exceptional_walls.py} reproduce the exceptional-type ranks in Appendix~\ref{sec:signed-app} using exact arithmetic.
\begin{enumerate}[label=\textup{S\arabic*},ref=\arabic*,leftmargin=2.7em]
\item\label{supp:signed-extraction} \emph{Fourier selection in the marked-fold extraction for signed graph norms}. Marked positive forms and independent contacts.
\item\label{supp:signed-factor-reduction} \emph{Reduction of signed graph norms to irreducible reflection factors}. Transitivity and fixed-reflection counts on each product factor.
\item\label{supp:classical-twin-lifts} \emph{Stable folds in signed twin blow-ups of Weyl bigraphs}. Stable lifts and the classical case analysis.
\item\label{supp:signed-type-d-census} \emph{Three parabolic reflection counts in type $D$}. The even-sign character calculation and the end cases.
\item\label{supp:classical-exceptional-types} \emph{Local colour reversal on parabolic orbits of classical and exceptional Weyl groups}. Reflection incidence matrices, including the exceptional $E_6$ parabolic.
\item\label{supp:exceptional-walls} \emph{Stable folds for the $F_4$, $H_3$ and $H_4$ graph norms}. The three covariance matrices and the six residual $F_4$ masks.
\end{enumerate}


\begin{thebibliography}{99}
\bibitem{BPR} S. Basu, R. Pollack and M.-F. Roy, \emph{Algorithms in Real Algebraic Geometry}, second edition, Springer, 2006, Chapters~8--10. \href{https://doi.org/10.1007/3-540-33099-2}{doi:10.1007/3-540-33099-2}.
\bibitem{CL} D. Conlon and J. Lee, \emph{Finite reflection groups and graph norms}, Advances in Mathematics \textbf{315} (2017), 130--165. \href{https://arxiv.org/abs/1611.05784}{arXiv:1611.05784}.
\bibitem{CORE} L. N. Coregliano, \emph{Bigraph percolation problems}, 2024. \href{https://arxiv.org/abs/2408.14257}{arXiv:2408.14257}.
\bibitem{DP} B. A. Davey and H. A. Priestley, \emph{Introduction to Lattices and Order}, second edition, Cambridge University Press, 2002, Chapter~4.
\bibitem{DGHRR} M. Dole\v{z}al, J. Greb\'{i}k, J. Hladk\'{y}, I. Rocha and V. Rozho\v{n}, \emph{Cut distance identifying graphon parameters over weak* limits}, Journal of Combinatorial Theory, Series~A \textbf{189} (2022), 105615. \href{https://arxiv.org/abs/1809.03797}{arXiv:1809.03797}.
\bibitem{GHL} F. Garbe, J. Hladk\'{y} and J. Lee, \emph{Two remarks on graph norms}, Discrete \& Computational Geometry \textbf{67} (2022), 919--929. \href{https://doi.org/10.1007/s00454-021-00280-w}{doi:10.1007/s00454-021-00280-w}.
\bibitem{HAT} H. Hatami, \emph{Graph norms and Sidorenko's conjecture}, Israel Journal of Mathematics \textbf{175} (2010), 125--150. \href{https://arxiv.org/abs/0806.0047}{arXiv:0806.0047}.
\bibitem{HH} H. Hatami, \emph{On generalizations of Gowers norms and their geometry}, \href{https://arxiv.org/abs/0903.3237}{arXiv:0903.3237} (2009).
\bibitem{HUM} J. E. Humphreys, \emph{Reflection Groups and Coxeter Groups}, Cambridge Studies in Advanced Mathematics~29, Cambridge University Press, 1990.
\bibitem{KMPW} D. Kr\'{a}l', T. L. Martins, P. P. Pach and M. Wrochna, \emph{The step Sidorenko property and non-norming edge-transitive graphs}, Journal of Combinatorial Theory, Series~A \textbf{162} (2019), 34--54. \href{https://arxiv.org/abs/1802.05007}{arXiv:1802.05007}.
\bibitem{LSCH} J. Lee and B. Sch\"ulke, \emph{Convex graphon parameters and graph norms}, Israel Journal of Mathematics \textbf{242} (2021), 549--563. \href{https://doi.org/10.1007/s11856-021-2112-6}{doi:10.1007/s11856-021-2112-6}.
\bibitem{LS} J. Lee and A. Sidorenko, \emph{On graph norms for complex-valued functions}, Journal of the London Mathematical Society \textbf{106} (2022), 1501--1538. \href{https://arxiv.org/abs/2101.12145}{arXiv:2101.12145}.
\bibitem{LOV} L. Lov\'{a}sz, \emph{Large Networks and Graph Limits}, American Mathematical Society Colloquium Publications~60, 2012. \href{https://doi.org/10.1090/coll/060}{doi:10.1090/coll/060}.
\bibitem{ATLAS} R. C. Read and R. J. Wilson, \emph{An Atlas of Graphs}, Oxford University Press, 1998. \href{https://doi.org/10.1093/oso/9780198532897.001.0001}{Oxford University Press}. \href{https://networkx.org/documentation/stable/reference/generated/networkx.generators.atlas.graph_atlas_g.html}{NetworkX atlas data and documentation}.
\bibitem{R} V. Rozho\v{n}, \emph{A characterization of cut-percolating bigraphs}, Hexagon, October 2026. \href{https://hexagonmath.org/pdf/2610.00193v1}{hexagon:2610.00193v1}.
\bibitem{SID} A. Sidorenko, \emph{Weakly norming graphs are edge-transitive}, Combinatorica \textbf{40} (2020), 601--604. \href{https://arxiv.org/abs/2003.13598}{arXiv:2003.13598}.
\end{thebibliography}
\end{document}